\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{geometry}
\usepackage{setspace}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=BrickRed,urlcolor=MidnightBlue]{hyperref}
\usepackage{enumitem}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\id}{id}

\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rad}{rad}

\DeclareMathOperator{\Frac}{Frac}

\makeatletter
\def\@evenhead{{\fontsize{7pt}{8pt}\selectfont\hfil QIYUE TANG\hfil\thepage}}
\def\@oddhead{{\fontsize{7pt}{8pt}\selectfont\thepage\hfil LAURENT POSITIVITY FOR GENERALIZED CLUSTER ALGEBRAS\hfil}}
\makeatother
\title[Laurent positivity for generalized cluster algebras]{Another Proof of Laurent Positivity\\for Generalized Cluster Algebras}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 9, 2026}
\subjclass[2020]{Primary 13F60; Secondary 05E05, 05E10, 16G20}
\keywords{Generalized cluster algebra, Laurent positivity, scattering diagram, finite algebra, Young permutation representation, Harder--Narasimhan factorization}
\hypersetup{pdftitle={Another Proof of Laurent Positivity for Generalized Cluster Algebras},pdfauthor={Qiyue Tang},pdfsubject={Laurent positivity in the original exchange coefficients},pdfkeywords={generalized cluster algebras, Laurent positivity, Young permutation representations}}
\begin{document}
\raggedbottom
\begin{abstract}
We prove Laurent positivity in the original exchange coefficients for
skew-symmetrizable Chekhov--Shapiro generalized cluster algebras of arbitrary
finite rank.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The positivity problem}

Fomin and Zelevinsky introduced cluster algebras in
\cite{FZ02}, motivated by total positivity and dual canonical bases.
A cluster is a transcendence basis, and mutation replaces one of its
variables by a rational expression determined by a binomial exchange
relation. Their Laurent phenomenon states that every cluster variable
is a Laurent polynomial in the variables of any cluster. They also
conjectured that the coefficients of these expansions are nonnegative
integer combinations of elements of the coefficient group.
The caterpillar argument of \cite[Theorem~2.1]{FZLaurent02} gives a
criterion for the Laurent property in polynomial exchange patterns.
In \cite{FZ07}, Fomin and Zelevinsky developed
principal coefficients, $F$-polynomials, and separation formulas,
organizing the dependence of cluster variables on the coefficient data.

Rank-two formulas provided explicit positive expansions and positive
bases. Lee, Li, and Zelevinsky \cite{LLZ14} constructed the greedy basis
using compatible pairs on Dyck paths. Lee and Schiffler \cite{LS15}
proved Laurent positivity for all skew-symmetric cluster algebras.
Gross, Hacking, Keel, and Kontsevich \cite{GHKK18} established the
skew-symmetrizable case through cluster scattering diagrams and theta
functions. Their construction identifies cluster monomials with theta
functions and derives Laurent positivity from positive wall functions.

Chekhov and Shapiro introduced generalized cluster algebras in a 2011
preprint, published as \cite{CS14}, to describe Teichm\"uller spaces of
surfaces with orbifold points. The orbifold mutations lead to quadratic
exchange polynomials; their algebraic definition allows homogeneous
exchange polynomials of arbitrary prescribed degrees. The coefficient
tuples mutate with the exchange matrix. They proved the generalized
Laurent phenomenon in Theorem~2.5 and established positivity for the
motivating orbifold transformations. Conjecture~5.1 asks for positivity
for reciprocal exchange polynomials with positive coefficients.
We use the corrected third
arXiv version of their paper.

The rank-two and coefficient theories developed alongside this
conjecture. Rupel \cite{Rupel13} extended greedy bases to generalized
rank-two algebras with monic palindromic exchange polynomials with positive
coefficients, using compatible gradings on maximal Dyck paths.
Nakanishi \cite{Nak15}
established formulas in terms of $c$-vectors, $g$-vectors, and
$F$-polynomials under normalization and quasi-reciprocity conditions.
Nakanishi and Rupel \cite{NR16} related these data to left and right
ordinary companion cluster algebras and recovered the companion variables
by specializations of generalized $F$-polynomials.

Cheung, Kelley, and Musiker \cite{CKM23} constructed scattering diagrams
and theta functions for reciprocal generalized cluster algebras.
Mou \cite{Mou24} developed generalized scattering diagrams by factoring
the exchange polynomials into binomials and proved positivity in the
factor parameters. The original exchange coefficients give a different
positivity question. If
\[
 P(z)=\prod_i(1+\alpha_i z),
\]
then those coefficients are the elementary symmetric functions
$e_s(\alpha)$. For example,
\[
 \alpha_1^2+\alpha_2^2=e_1(\alpha)^2-2e_2(\alpha).
\]
Thus a positive expression in the factor parameters can have a negative
coefficient when written in the original exchange generators.

Burcroff, Lee, and Mou \cite{BLM25a,BLM25b} resolved this coefficient
positivity problem. Their result was announced in 2024; the PNAS article
and the detailed proof appeared in 2025. They introduced tight
gradings on Dyck paths and used them to count rank-two wall coefficients
in the original polynomial coefficients. Their two proofs
\cite[Sections~5.4--5.5]{BLM25b} use shadowed gradings and the
one-bending property of broken lines; the second compares the
shadowed-grading and broken-line recursions directly.
They then proved positivity
for several incoming walls, passed to arbitrary rank, and obtained
Laurent positivity and positive theta-function structure constants.
Their Laurent theorem \cite[Theorem~7.9 and Section~7.2]{BLM25b} covers arbitrary finite
rank, skew-symmetrizable exchange matrices, frozen variables, and
nonreciprocal exchange polynomials. Theorem~\ref{thm:main} below gives
another proof of this Laurent-positivity statement.

Quiver moduli provide a related description of the local wall
coefficients. Reineke and Weist \cite{RW13} expressed tropical-vertex
functions through Euler characteristics of stable bipartite quiver
moduli. Burcroff, Lee, Mou, Musiker, and Reineke \cite{BLMMR26} combined
these formulas with tight gradings to study coefficient formulas and
Weyl symmetry. On the structural side, Ramos and Whiting \cite{RW25}
realized generalized cluster algebras of geometric type as subquotients
of ordinary cluster algebras. Akagi and Nakanishi \cite{AN26} extended
the comparison to arbitrary semifields and composite cluster patterns;
their Remark~6.5 discusses the distinction between positivity in factor
parameters and in exchange coefficients. In the quantum setting,
Ye \cite{Ye26} constructed scattering diagrams for reciprocal data
with a specified compatibility normalization and proved positivity in
the factor parameters.

\subsection{The attached algebra}

Our local construction uses a finite algebra with a particle-permutation
action. Fix coprime integers $a,b>0$, positive integers $p,q$ with
$pa-qb=1$, and $k\ge1$. In the variables
$a_1,\ldots,a_{ka},b_1,\ldots,b_{kb}$, consider the system with parameter $T$:
\begin{equation}\label{intro:gale}
 a_i^p\prod_{j=1}^{kb}(a_i-b_j)=T^b,
 \qquad
 (-b_j)^q\prod_{i=1}^{ka}(a_i-b_j)=T^a.
\end{equation}
The group $G_k=S_{ka}\times S_{kb}$ permutes the particles of each
color. The horizontal solution algebra, completed at $T=0$, is finite
free over $\C[[T]]$. Its core consists of the factors whose coordinates
tend to zero. Its attached factor consists of those whose coordinates
have nonzero limits; let $\cD_k^{p,q}$ be its special fiber. Each
selected point contributes its full Artin local algebra.
Section~\ref{geo:sec-gale} treats the same construction with any positive
integer multiplicity on the mixed factors.

For finite alphabets $\alpha$ and $\beta$, let $f_{a,b}(U)$ be the
two-input wall function in direction $(a,b)$, with formal ray variable
$U$ and input polynomials
$\prod_i(1+\alpha_i z)$ and $\prod_j(1+\beta_j z)$.
We prove
\begin{equation}\label{intro:character}
 [U^k]f_{a,b}(U)=\omega_\alpha\omega_\beta\,\ch(\cD_k^{p,q}).
\end{equation}
Here $\ch$ is the Frobenius characteristic, and $\omega$ is the
involution of the ring of symmetric functions sending the complete
homogeneous function $h_j$ to the elementary function $e_j$; apply it
before evaluating in the finite alphabets. The equality holds for every
positive pair $(p,q)$ satisfying $pa-qb=1$ and every $k$.
An equivariant deformation shows that $\cD_k^{p,q}$ is a sum of Young
permutation representations. Consequently
\begin{equation}\label{intro:elementary}
 [U^k]f_{a,b}(U)=
 \sum_{\lambda\vdash ka,\,\mu\vdash kb}
 n_{\lambda\mu}e_\lambda(\alpha)e_\mu(\beta),
 \qquad n_{\lambda\mu}\in\Z_{\ge0},
\end{equation}
where the indices are partitions and $e_\lambda=\prod_i e_{\lambda_i}$.
This gives positivity in the exchange coefficients at every multiple
of the primitive direction. The integers $n_{\lambda\mu}$ are the
universal coefficients counted by tight gradings in
\cite[Theorem~4.10]{BLMMR26}. Equation~\eqref{intro:character}
derives them from the attached factor by an equivariant algebraic
construction.

Products of linear forms are classical objects of Gale duality
\cite{BS08}. Toric quantum Stanley--Reisner presentations and finite
factors selected by valuations occur in Gonz\'alez--Woodward
\cite{GW19}. The construction here identifies the full symmetric-group
character of the attached factor of \eqref{intro:gale} with a wall
coefficient. A deformation separating the core and attached particles
produces an induced-character identity, uniformly over the positive
B\'ezout pairs. This identity is compared with a framed
Harder--Narasimhan factorization to prove \eqref{intro:character}.

The proof includes a cut degeneration, the required finite-algebra
comparisons, and the equivariant deformation.
Rimmer studied regular equivariant deformations and their permutation
representations \cite[Corollary~6.2.8 and Section~8.1]{Rimmer95}.
Here polynomial Hermite interpolation constructs the deformation and
controls the directions transverse to the coordinate-equality strata.
The thin-quiver quotients and alternation have antecedents in
Franzen \cite{Franzen15}, and the polynomial factorization is a form of
the Chow--Hall factorization of Franzen and Reineke \cite{FR18}.
We adapt the separated-center proof and formal transport arguments of
\cite[Sections~3--4]{OpenAI26}. The passage from two inputs to arbitrary
rank follows the scattering-diagram reduction of
\cite[Section~9]{BLM25b}; we give its labeled induction and mutation
comparison with integral ambient normals. The generalized Laurent
phenomenon \cite{CS14}, convex-polytope shellability \cite{BM71}, and
standard completion and regular-sequence results \cite{Stacks} supply
the background facts.

Finally, Section~\ref{coeff:section} constructs finite rational algebras
of dimensions $n_{\lambda\mu}$ and gives a finite construction for every
integer coefficient of a universal Laurent expansion associated with a
prescribed mutation word.

\section{Generalized cluster patterns}\label{sec:patterns}

We write \(\N=\Z_{\ge0}\) and \([c]_+=\max(c,0)\).
All lattices are free abelian groups of finite rank. The coefficient
group \(\PP\) is a torsion-free abelian multiplicative group; hence
\(\Z[\PP]\) is an integral domain. Its positive semiring
\(\N[\PP]\) consists of finite sums of elements of \(\PP\) with
nonnegative integral coefficients. Frozen variables are invertible
throughout and can equivalently be incorporated into this group.

\subsection{Degree-separated exchange matrices}
Fix \(n\) mutable and \(N-n\) frozen indices. A seed consists of
algebraically independent variables \(x_1,\ldots,x_N\), an integral
\(N\times n\) matrix \(\widetilde B=(b_{ij})\), positive degrees
\(r_1,\ldots,r_n\), and coefficient tuples
\(q_i=(q_{i,0},\ldots,q_{i,r_i})\) in \(\PP\).
The principal \(n\times n\) part \(B\) is skew-symmetrizable:
\[
 DB=-B^tD,\qquad D=\diag(\delta_1,\ldots,\delta_n),
 \quad \delta_i\in\Z_{>0}.
\]
The matrix is degree-separated: the usual physical exchange matrix is
\(B\diag(r_i)\). This convention avoids divisibility conditions on its
columns. If a physical matrix and divisible degrees are given first,
division of the \(i\)-th column by \(r_i\) gives the present matrix.
Skew-symmetrizability is preserved by this change: a symmetrizer
\(D_{\rm phys}\) is replaced by
\(D_{\rm phys}\diag(r_i)^{-1}\), followed by multiplication by a
common denominator.

For a mutable index \(k\), let
\[
 M_k^+=\prod_{i=1}^N x_i^{[b_{ik}]_+},\qquad
 M_k^-=\prod_{i=1}^N x_i^{[-b_{ik}]_+}.
\]
Mutation replaces \(x_k\) by the rational function determined by
\begin{equation}\label{patterns:exchange}
 x_kx'_k=\sum_{s=0}^{r_k}q_{k,s}
                  (M_k^+)^{r_k-s}(M_k^-)^s,
 \qquad x'_i=x_i\quad(i\ne k).
\end{equation}
The matrix changes by
\begin{equation}\label{patterns:matrix}
 b'_{ij}=
 \begin{cases}
 -b_{ij},&i=k\text{ or }j=k,\\
 b_{ij}+r_k\bigl([b_{ik}]_+b_{kj}
                     +b_{ik}[-b_{kj}]_+\bigr),&i,j\ne k.
 \end{cases}
\end{equation}
Frozen rows obey the same rule. The degrees and symmetrizer remain fixed.

\subsection{Coefficients and representatives}
Put \(\bar q_{i,s}=q_{i,s}/q_{i,0}\). The coefficient rule is
\begin{equation}\label{patterns:coefficients}
 \begin{split}
 q'_{k,s}&=q_{k,r_k-s},\\
 \bar q'_{j,s}&=
 \begin{cases}
 \bar q_{j,s}q_{k,0}^{-s b_{kj}},&b_{kj}\ge0,\\
 \bar q_{j,s}q_{k,r_k}^{-s b_{kj}},&b_{kj}\le0,
 \end{cases}\qquad (j\ne k).
 \end{split}
\end{equation}
For \(j\ne k\), the common scale \(q'_{j,0}\in\PP\) is free.
Equations \eqref{patterns:exchange}--\eqref{patterns:coefficients}
are the Chekhov--Shapiro rules, with the order of each coefficient tuple
chosen to agree with \eqref{patterns:exchange}. Mutation reverses the
exchange polynomial at the mutated index, including for nonreciprocal
coefficient tuples.

A pattern assigns seeds to the vertices of the regular labeled
\(n\)-valent tree, with adjacent seeds related by the corresponding
mutation. After one seed is fixed, choose the common scales along every
edge oriented away from it. The \emph{canonical representative} used
below takes \(q'_{j,0}=q_{j,0}\) for \(j\ne k\) on those edges.
All other permitted choices are related by the coefficient rescalings
proved in Section~\ref{wall:mutation}.

The generalized cluster algebra is the \(\Z[\PP]\)-subalgebra of
\(\Frac(\Z[\PP])(x_1,\ldots,x_N)\) generated by the mutable
variables at all seeds, with the fixed frozen variables and their
inverses included in the coefficient ring. A cluster monomial has
nonnegative exponents in the mutable variables of one seed and arbitrary
integral exponents in the frozen variables.

\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Laurent positivity]\label{thm:main}
In a Chekhov--Shapiro generalized cluster pattern of arbitrary finite
rank, every cluster monomial has a Laurent expansion in the variables
of any seed with coefficients in \(\N[\PP]\).

Take the exchange coefficients of a chosen seed to be
independent symbols, with invertible endpoints, and use the canonical
representative rooted at that seed. Every such Laurent expansion has
coefficients in
\begin{equation}\label{patterns:positive-ring}
 R_+=\N\bigl[q_{i,0}^{\pm1},q_{i,r_i}^{\pm1},
                 q_{i,s}\; (1\le i\le n,\ 0<s<r_i)\bigr].
\end{equation}
\end{theorem}
\end{minipage}\par

The first assertion follows from the universal second assertion and the
rescaling argument below. If the endpoints of the reference exchange
polynomials equal one, \eqref{patterns:positive-ring} is the polynomial
semiring in their intermediate coefficients. An arbitrary permitted
normalization may introduce inverses of intermediate coefficients;
the invariant assertion for such a representative is positivity in
\(\N[\PP]\).

We use the following Laurent theorem.
\begin{theorem}[Chekhov--Shapiro Laurent phenomenon,
  {\cite[Theorem~2.5]{CS14}}]\label{thm:laurent}
Every variable in a generalized cluster pattern is a Laurent polynomial
over \(\Z[\PP]\) in the variables of any seed.
\end{theorem}
The theorem applies to the coefficient rule
\eqref{patterns:coefficients}, including nonreciprocal tuples.
Its free-abelian coefficient-group formulation in \cite{CS14} gives the
statement above: a finite mutation word involves finitely many
coefficient elements and common scales, whose subgroup in \(\PP\)
is finitely generated and torsion-free, hence free abelian.
To include arbitrary frozen rows, choose for each frozen index \(f\)
a positive \(\delta_f\) divisible by every mutable \(\delta_i\).
Add frozen columns with
\[
 b_{if}=-\delta_f b_{fi}/\delta_i\quad(i\le n),
 \qquad b_{fg}=0\quad(f,g>n).
\]
The resulting square matrix is integral and skew-symmetrizable by
\(\diag(\delta_1,\ldots,\delta_N)\).
Assign degree one to the added columns and apply the Laurent theorem
along the prescribed mutable directions. The restriction is the
original rectangular pattern, proving the stated formulation.

\begin{remark}\label{patterns:specialization}
Zero intermediate coefficients, or intermediate coefficients that are
positive sums in another coefficient group, are obtained by specializing
the universal polynomial expression after Theorem~\ref{thm:main} is
proved. Endpoints are specialized to units. Since no intermediate
coefficient is inverted in \eqref{patterns:positive-ring}, these
specializations preserve both the exchange relation and positivity.
\end{remark}

\section{Finite Gale algebras}\label{geo:sec-gale}

Fix relatively prime positive integers $a,b$, an integer $m\geq1$, and
positive integers $p,q$ such that
\begin{equation}\label{geo:bezout}
 pa-qb=1.
\end{equation}
Such a positive pair exists, since one can add a sufficiently large
multiple of $(b,a)$ to any integral solution. Throughout the next three
sections these integers are fixed. Set $G_0=\{1\}$. For $k\geq1$, put
\[
 A=ka,\qquad B_0=kb,\qquad G_k=S_A\times S_{B_0}.
\]
The two symmetric groups act by permuting the coordinates of their
respective colors. Consider the square polynomial system
\begin{align}
 a_i^p\prod_{j=1}^{B_0}(a_i-b_j)^m&=T^b
       &&(1\leq i\leq A),\label{geo:gale-a}\\
 (-b_j)^q\prod_{i=1}^{A}(a_i-b_j)^m&=T^a
       &&(1\leq j\leq B_0).\label{geo:gale-b}
\end{align}
All factors selected from this system will be full scheme-theoretic
factors. In particular, a multiple solution contributes its entire
Artin local algebra.

\subsection{A numerical identity and the valuation criterion}

Set
\[
 N_A=p+mkb,\qquad N_B=q+mka,\qquad
 M_k=\max\{kaN_A,kbN_B\}.
\]
For integers $0\leq u\leq ka$, $0\leq v\leq kb$, not both zero, write
\[
 \Delta=bu-av,\qquad D_0=N_Au-N_Bv.
\]
Equation~\eqref{geo:bezout} gives
\begin{equation}\label{geo:integer-identity}
 bD_0=N_A\Delta+v.
\end{equation}
Consequently $D_0$ has the sign of $\Delta$ whenever $\Delta\neq0$.
Indeed, the only case requiring an estimate is $\Delta<0$, when
$N_A\Delta+v\leq-N_A+kb<0$. If $\Delta=0$, relative primality gives
$(u,v)=\ell(a,b)$ for an integer $1\leq\ell\leq k$, and then
$D_0=\ell$. Thus $D_0$ is nonzero for every nonempty choice of particles,
and $|D_0|\leq M_k$ by the bounds on $u$ and $v$.

First replace the right sides of \eqref{geo:gale-a}--\eqref{geo:gale-b}
by independent nonzero parameters. This gives the polynomial moment map
\[
 (\mathbf a,\mathbf b)\longmapsto
 \left(
 a_i^p\prod_j(a_i-b_j)^m,
 (-b_j)^q\prod_i(a_i-b_j)^m
 \right)_{i,j}.
\]
Its inverse image of the target torus is finite over that torus. To see
this, apply the valuative criterion. Let $R$ be a discrete valuation ring
whose target parameters are units, and suppose a solution is given over
its fraction field. If the smallest coordinate valuation $\nu$ were
negative, divide all coordinates
by a coordinate of valuation $\nu$ and choose one nonzero residue value
of the resulting tuple. Let its cluster contain $u$ particles of the
first color and $v$ of the second. Multiply the first-color equations in
this cluster and divide by the second-color equations in it. Every
internal mixed difference cancels. A difference from a cluster coordinate
to a coordinate outside the cluster has valuation exactly $\nu$.
The valuation of the quotient is therefore
\[
 \nu\{pu-qv+m u(B_0-v)-m v(A-u)\}=\nu D_0.
\]
The right side of the quotient is a unit. This contradicts
$D_0\neq0$. Hence all coordinates are integral over $R$. Their equations
have unit right sides, so the extension remains in the inverse image of
the target torus. Uniqueness follows from separatedness. The DVR
criterion applies to this finite-type morphism over a Noetherian base;
it is proper, and an affine proper morphism is finite.

For the central system, fix an extension of the $T$-adic valuation to
$\overline{\C((T))}$, normalized by $\val(T)=1$. For a DVR specialization
the same calculation, with that DVR's valuation, yields
\begin{equation}\label{geo:cluster-valuation}
 \nu D_0=\val(T)\Delta.
\end{equation}
The sign information in \eqref{geo:integer-identity} excludes $\nu<0$.
For the normalized central valuation, if all coordinates have positive
valuation, apply the argument to their smallest valuation. Then $\Delta\neq0$,
and the two nonzero integers $\Delta,D_0$ have the same sign. Thus
\begin{equation}\label{geo:valuation-gap}
 \nu=\frac{|\Delta|}{|D_0|}\geq\frac1{M_k}.
\end{equation}
Every mixed difference then has valuation at least $\nu$.

\subsection{The possible nonzero centers}

Consider a cluster with common nonzero residue $c$, containing $u$
first-color and $v$ second-color particles.
In the quotient of its equations the internal mixed differences cancel,
and the framing and external factors are units. Thus
$0=\val(T)(bu-av)$, so $bu-av=0$. The cluster contains
$\ell(a,b)$ particles. Every nonzero cluster is balanced in this sense;
the zero cluster is balanced as well, because the total charge is
$k(a,b)$.

The framing contribution to the limiting quotient for this cluster is
$(-1)^{qb\ell}c^\ell$. Its interaction with an external balanced cluster
of charge $h(a,b)$ contributes $(-1)^{mab\ell h}$. Hence
\[
 c^\ell=(-1)^{qb\ell+mab\ell(k-\ell)}
          =\sigma_k^\ell,
 \qquad \sigma_k=(-1)^{qb+mab(k-1)}.
\]
The last equality uses the evenness of $\ell(\ell-1)$. Define
\begin{equation}\label{geo:center-polynomial}
 P_k(z)=\prod_{h=1}^k(z^h-\sigma_k^h).
\end{equation}
Every nonzero center is a root of $P_k$, and $P_k(0)\neq0$.

\begin{proposition}\label{geo:finite}
The horizontal closure of
\eqref{geo:gale-a}--\eqref{geo:gale-b}, completed at $T=0$, is a
finite free $\C[[T]]$-algebra. It has $G_k$-stable direct factors
consisting respectively of the solutions for which all particle
coordinates have positive valuation and those for which all have
valuation zero. Denote the special-fiber algebras of the full family
and these two factors by
\[
 \cB_k^{p,q},\qquad \cC_k^{p,q},\qquad \cD_k^{p,q}.
\]
Their $G_k$-characters agree with those of their generic fibers.
We set $\cB_0^{p,q}=\cC_0^{p,q}=\cD_0^{p,q}=\C$.
\end{proposition}

\begin{proof}
By horizontal closure we mean that the equation ideal is saturated with
respect to $T$. Hence $T$ is a nonzerodivisor, every minimal prime avoids
$T$, and every special support point is a specialization of the generic
locus. The generic fiber is finite by the moment-map argument.
Equation~\eqref{geo:cluster-valuation} excludes a point at infinity of
the projective horizontal closure above $T=0$: any such point would
give, after taking a curve through it and normalizing, a solution with
a coordinate of negative valuation. Equation~\eqref{geo:center-polynomial}
then shows that the special support is finite. The projective closure
is consequently quasi-finite near this fiber and is finite there.
Its affine horizontal closure has the same germ. Flatness of Noetherian
completion preserves the injectivity of multiplication by $T$, giving a
finite
torsion-free, hence free, module over the DVR $\C[[T]]$.

The special support is contained in the finite set of tuples whose
coordinates belong to $\{0\}\cup\{P_k=0\}$. The complete algebra
therefore splits into the full factors supported at these tuples.
This splitting can equivalently be obtained by lifting the idempotents
of its special fiber. The all-zero tuples define the core factor, and
the tuples with no zero coordinate define the attached factor. These
conditions are $G_k$-invariant. The other tuples give the remaining
direct factor. Because a finite group in characteristic zero
has central isotypic projectors, every isotypic part of a finite free
equivariant $\C[[T]]$-module is free with the same rank in its special
and generic fibers. This proves the character assertion.
\end{proof}

\section{Cut degenerations and chamber algebras}\label{geo:sec-cut}

Gale duality for complete intersections uses products of linear
forms~\cite{BS08}. Positive-valuation factors obtained by completion and
parameter inversion also occur in the toric construction of
Gonz\'alez--Woodward~\cite{GW19}.

Let $Q=(V,E)$ be a finite connected directed graph without oriented
cycles; multiple arrows are permitted. Its incidence map is
\[
 \partial:\Z^E\longrightarrow\Z^V_0,
 \qquad e\longmapsto e_{\mathrm{head}(e)}-e_{\mathrm{tail}(e)},
\]
where $\Z^V_0$ consists of the vectors with coordinate sum zero.
The potential lattice and its quotient are
\begin{equation}\label{geo:lattices}
 L=\left\{(d_{\mathrm{head}(e)}-d_{\mathrm{tail}(e)})_{e\in E}:
                 d\in\Z^V\right\},
 \qquad N=\Z^E/L.
\end{equation}
The coboundary $\partial^*:\Z^V/\Z\mathbf1\to\Z^E$ is dual to
$\partial$ and has image $L$. A reduced incidence matrix of a spanning
tree has determinant
$\pm1$. It follows that $L$ is saturated and $N$ is a free lattice of
rank $n=|E|-|V|+1$.

Write $\nu_e$ for the image of $e$ in $N$. Choose a basis
$\eta_1,\ldots,\eta_n$ of $N^*$ and put
\begin{equation}\label{geo:linear-forms}
 \ell_j(\mathbf w)=\sum_{e\in E}\langle\eta_j,\nu_e\rangle w_e.
\end{equation}
The common zero space of these forms is $L_\C$. Equivalently,
$w_e=h_{\mathrm{head}(e)}-h_{\mathrm{tail}(e)}$ for vertex coordinates
$h$, determined up to a common constant. The ideal generated by the
$\ell_j$ is the ideal of $L_\C$ and is preserved by graph automorphisms.

Fix a rational vector $\theta\in\Q^V_0$ such that
$\theta(S):=\sum_{v\in S}\theta_v\neq0$ for every nonempty proper
subset $S\subset V$. Assume there is a strictly positive rational arrow
weight $\varpi$ with $\partial\varpi=\theta$. For a subset $S$, let
$\operatorname{Out}(S)$ be the set of arrows leaving it and define
\[
 E_S(\mathbf w)=\prod_{e\in\operatorname{Out}(S)}w_e,
 \qquad J_\theta=(E_S:\theta(S)<0).
\]

\subsection{The exact initial ideal}

Let $I_L\subset\C[\mathbf w]$ be the lattice ideal generated by
$\mathbf w^{l_+}-\mathbf w^{l_-}$ for $l\in L$, with disjoint positive
and negative supports. It is also the kernel of
$\C[\mathbf w]\to\C[N]$, $w_e\mapsto X^{\nu_e}$. Use the
maximum-weight convention for initial terms.

\begin{lemma}\label{geo:cut-initial}
One has $\operatorname{in}_{\varpi}(I_L)=J_\theta$.
\end{lemma}

\begin{proof}
For the potential $d=1_S$, the positive part of its coboundary is the
incoming cut and the negative part is the outgoing cut. If
$\theta(S)<0$, the outgoing monomial has greater weight; hence
$J_\theta\subseteq\operatorname{in}_{\varpi}(I_L)$.

For the opposite inclusion, shift an integral potential by a constant
and decompose it into its nonempty proper threshold sets:
\[
 d=\sum_{h=\min d+1}^{\max d}1_{S_h},\qquad
 S_h=\{v:d_v\geq h\}.
\]
The decomposition of $l=\partial^*d$ is conformal: on each arrow all
nonzero summands have the same sign. If $\theta\cdot d>0$, some
$S_h$ has positive weight, and its incoming cut, which is the outgoing
cut of its negative-weight complement, divides $\mathbf w^{l_+}$.
The case $\theta\cdot d<0$ follows by changing $d$ to $-d$.
If $\theta\cdot d=0$ and $l\neq0$, the nonzero threshold weights
include both signs. Thus both monomials of the tied binomial belong
to $J_\theta$.

Finally, group a polynomial in $I_L$ by its $N$-degree. The sum of its
coefficients in each group is zero. Each maximum-weight monomial in
such a nonzero group has another monomial of no greater weight in the
same group. Their quotient difference is a monomial multiple of a
lattice binomial; the strict or tied argument places the chosen leading
monomial in $J_\theta$. The assertion follows for every polynomial in
$I_L$.
\end{proof}

Choose $e\geq1$ such that $e\varpi$ and $e\theta$ are integral, and
write $T=t^e$. For $l=\partial^*d$ with $\theta\cdot d\geq0$, form
\begin{equation}\label{geo:rees-binomial}
 \mathbf w^{l_+}-t^{e\theta\cdot d}\mathbf w^{l_-}.
\end{equation}
Reverse the two terms when necessary, and retain a tied binomial
unchanged. The ideal of these homogenizations, denoted by $I_\theta^h$,
is the weight-homogenization of $I_L$. Indeed, grouping by $N$-degree
and subtracting a minimum-weight monomial in each group expresses a
general homogenization as a polynomial combination of the binomial
ones, with nonnegative powers of $t$. The resulting Rees algebra is
flat over $\C[t]$ and has special fiber $\C[\mathbf w]/J_\theta$.
The standard monomials of a refinement of the weight order form a
$\C[t]$-basis.

\subsection{A finite basis for the cut quotient}

The flow polytope
\[
 \mathcal P_\theta=\{u\in\R^E:u_e\geq0, \partial u=\theta\}
\]
has dimension $n$, since it contains the strictly positive point
$\varpi$. It is bounded: a recession direction would be a nonnegative
circulation, whereas successive removal of sources in an acyclic
graph shows that such a circulation is zero. At a vertex, the positive
support has no undirected cycle, since a signed cycle would allow a
small perturbation in both directions. It is connected, since a
component $S$ would otherwise have $\theta(S)=0$. Its positive
support is therefore a spanning tree $T_0$.

Restriction gives an integral isomorphism
\[
 \ker\partial\longrightarrow\Z^{E\setminus T_0}.
\]
One prescribes the complementary coordinates and solves for the tree
coordinates using its unimodular reduced incidence matrix. Locally at
the vertex, all tree coordinates remain strictly positive. The local
feasible cone is consequently the positive orthant in the coordinates
$E\setminus T_0$. These zero coordinates define distinct genuine
facets, so $\mathcal P_\theta$ is simple. A coordinate which can vanish
defines a facet, because its zero face contains a vertex. A remaining
coordinate never vanishes and is treated as a ghost vertex of the dual
complex.

The nonface ideal of this complex is exactly $J_\theta$. If a prescribed
zero-arrow set $I$ is infeasible, rational Farkas separation gives a
potential $d$ with
\[
 d_{\mathrm{head}(e)}-d_{\mathrm{tail}(e)}\geq0
       \quad(e\notin I),\qquad \theta\cdot d<0.
\]
After a shift and multiplication by a positive integer, decompose $d$
into threshold indicators. An allowed arrow cannot leave a threshold
set. Since the sum of their $\theta$-weights is negative, one threshold
$S$ satisfies $\theta(S)<0$ and $\operatorname{Out}(S)\subseteq I$.
Conversely, if all arrows leaving such an $S$ vanish, then a feasible
flow would satisfy
$\theta(S)=\operatorname{inflow}(S)\geq0$, a contradiction.

For $n>0$, translate the polytope by an interior point before taking
its relative polar. Its dual simplicial boundary complex, with the
ghost variables killed, is thus
the complex of $J_\theta$. Its facets are the sets $E\setminus T_0$
for feasible spanning trees. A convex polytope boundary admits a
shelling~\cite{BM71}. Let $F_1,\ldots,F_t$ be the shelling facets and
$R_j\subseteq F_j$ their restriction faces. The new faces at step $j$
are exactly the interval $[R_j,F_j]$. Write
$\mathbf w_R=\prod_{e\in R}w_e$ for $R\subseteq E$.

On each facet the coefficient matrix of
\eqref{geo:linear-forms} is invertible, by the tree-complement
isomorphism: under $N^*=\ker\partial$, this matrix restricts a basis of
circulations to the edges outside $T_0$, so its determinant is $\pm1$.
Set $A_0=\C[\ell_1,\ldots,\ell_n]$. This is a polynomial
subring: restriction to any facet makes its generators independent
linear coordinates. Let $\Delta_j$ be the complex generated by the
first $j$ facets, and let $\C[\Delta_j]$ denote its face ring. The kernel of
\[
 \C[\Delta_j]\longrightarrow\C[\Delta_{j-1}]
\]
is $\mathbf w_{R_j}\C[w_e:e\in F_j]$. Indeed, these are exactly its
new monomials; every variable outside $F_j$ annihilates this kernel,
since a face containing $R_j$ could belong neither to an older facet
nor outside the new facet. The kernel is a free rank-one $A_0$-module
generated by $\mathbf w_{R_j}$. Beginning with the first facet and
lifting the preceding monomial basis at each step gives
\begin{equation}\label{geo:shelling-basis}
 \C[\mathbf w]/J_\theta
       =\bigoplus_{j=1}^{t} A_0\,\mathbf w_{R_j}
       \quad\text{as an }A_0\text{-module}.
\end{equation}
Independence follows by reducing a relation to the preceding partial
complex and then using the free rank-one kernel. In particular the
$\ell_j$ form a regular sequence, and
\begin{equation}\label{geo:cut-algebra}
 H_\theta=\C[\mathbf w]/(J_\theta,\ell_1,\ldots,\ell_n)
\end{equation}
is finite dimensional. If $n=0$, the graph is a tree and the feasible
polytope is a point. Deleting any edge gives a negative-weight cut
whose sole outgoing arrow is that edge. Thus every $w_e$ lies in
$J_\theta$, and $H_\theta=\C$.

\subsection{The complete positive factor}

\begin{proposition}\label{geo:rees-factor}
Let a finite group $G$ act by automorphisms of $Q$ preserving $\theta$.
For a sufficiently divisible ramification $T=t^e$, there is a finite
free equivariant
$\C[[t]]$-algebra with special fiber $H_\theta$ whose generic fiber is
exactly the full factor of the Gale system
\begin{equation}\label{geo:general-gale}
 \ell_j(\mathbf w)=0,\qquad
 \mathbf w^{\partial^*d}=t^{e\theta\cdot d}
       \quad(d\in\Z^V/\Z\mathbf1)
\end{equation}
on which all arrow coordinates have positive valuation. Its special
and generic fibers have the same ungraded $G$-character.
\end{proposition}

\begin{proof}
Average $\varpi$ over $G$ and enlarge $e$ to clear its denominators.
This preserves positivity and the incidence sum, so the Rees
construction is equivariant. The Rees ring is Noetherian and flat over
$\C[t]$. Complete it at the maximal ideal $(t,\mathbf w)$ and then
divide by the $\ell_j$; call the result $S_\theta$. The completion is
Noetherian and local, and flatness of completion preserves the regularity
of $t$. Its quotient modulo $t$ is the completion of
$\C[\mathbf w]/J_\theta$ at the arrow ideal. Equation~\eqref{geo:shelling-basis}
and flatness of this completion show that $\ell_1,\ldots,\ell_n$ remains
regular there. Thus $(t,\ell_1,\ldots,\ell_n)$ is a regular sequence,
all of whose elements lie in the maximal ideal. Such a sequence in a
Noetherian local ring can be permuted, so $t$ remains a nonzerodivisor
after the linear section~\cite{Stacks}.

The arrow ideal of $S_\theta/tS_\theta=H_\theta$ is nilpotent. Thus
the $(t,\mathbf w)$-adic and $t$-adic topologies on $S_\theta$ are
cofinal. Lift the basis in \eqref{geo:shelling-basis}. Successive
reduction modulo $t$ expresses every element of $S_\theta$ as a
$\C[[t]]$-linear combination of these lifts. A relation among them
has all its coefficients divisible by $t$; cancel $t$ and repeat.
Separatedness proves independence. Hence $S_\theta$ is finite free.

Put
\[
 A'=\C[[t]][\mathbf w]/(I_\theta^h,\ell_1,\ldots,\ell_n).
\]
Its $(t,\mathbf w)$-adic completion is $S_\theta$. The completion
map is flat and is surjective, because the finite basis lifts and
all their $\C[[t]]$-coefficients already lie in $A'$. Its finitely
generated kernel $J$ satisfies $J/J^2=0$ and is generated by an
idempotent. Consequently
\begin{equation}\label{geo:actual-factor}
 A'\simeq S_\theta\times A'_{\mathrm{other}}.
\end{equation}
After inverting $t$, this is a direct-factor decomposition of the
polynomial Gale algebra. If $E\neq\varnothing$, acyclicity supplies an
integral potential strictly increasing on every arrow. Its lattice
relation sets a product involving every arrow coordinate equal to a
nonzero power of $t$, so all arrow coordinates are invertible.
If $E=\varnothing$, the graph has one vertex and both generic algebras
are $\C((t))$. Thus the generic relations are precisely
\eqref{geo:general-gale}.

On $S_\theta$ each arrow is topologically nilpotent, so every residue
point of its generic fiber has positive arrow valuations. Conversely,
take a full Artin local factor of the generic system with this
property, after a finite complete valued-field extension. Its arrow
multiplication operators are integral over the valuation ring: each
is a positive-valuation scalar plus a nilpotent operator. The ring
generated by these operators is finite over the valuation ring, and
they are topologically nilpotent. The polynomial homomorphism is
therefore continuous for $(t,\mathbf w)$ and factors through the
completion. The idempotent decomposition therefore contains this entire
Artin factor. For any $\overline{\C((t))}$-point with positive arrow
valuations, evaluation in a finite complete field of definition is
continuous and therefore factors through $S_\theta$. Since
$S_\theta[t^{-1}]$ is finite and is a direct factor of the generic
polynomial algebra, this point is isolated. This characterizes the
selected factor exactly. Finally, apply the isotypic projectors to
the finite free family to obtain the character equality.
\end{proof}

\subsection{The two neighboring chambers}

Apply the construction to the graph with vertices
$A_1,\ldots,A_{ka}$, $B_1,\ldots,B_{kb}$, and $\infty$, and arrows
\[
 B_j\longrightarrow A_i\ (m\text{ copies}),\qquad
 \infty\longrightarrow A_i\ (p\text{ copies}),\qquad
 B_j\longrightarrow\infty\ (q\text{ copies}).
\]
Set the potential at $\infty$ equal to zero. The arrow coordinates
are then $a_i-b_j$, $a_i$, and $-b_j$. Define
\[
 \theta_0=(b\text{ on }A_i,\,-a\text{ on }B_j,\,0\text{ at }\infty),
 \quad
 \kappa=(N_A\text{ on }A_i,\,-N_B\text{ on }B_j,\,-k\text{ at }\infty).
\]
Let $\theta_\delta=\theta_0-\delta\kappa$ and
$\delta_\pm=\pm(2M_k+1)^{-1}$. A positive lift of $\theta_0$ has
weights $1/(2mk)$ on the mixed arrows, $b/(2p)$ on the arrows from
the frame, and $a/(2q)$ on the arrows to the frame. The bounds
$M_k\geq mk$, $M_k\geq p/b$, and $M_k\geq q/a$ show that subtracting
$\delta_\pm$ from every weight keeps them positive and changes their
incidence sum to $\theta_{\delta_\pm}$.

These two characters are generic. It suffices to consider a subset
not containing $\infty$, with particle counts $(u,v)$. Its weight is
$\Delta-\delta D_0$. If $\Delta\neq0$, then
$|\delta D_0|<1/2$, so its sign is that of $\Delta$. If $\Delta=0$,
then $D_0=\ell>0$ and its weight is nonzero. Complements handle the
subsets containing the frame. Write
$H_-=H_{\theta_{\delta_-}}$ and $H_+=H_{\theta_{\delta_+}}$.

\begin{corollary}\label{geo:chambers}
There are isomorphisms of ungraded $G_k$-representations
\begin{equation}\label{geo:chamber-identities}
 \cB_k^{p,q}\simeq H_-,\qquad \cC_k^{p,q}\simeq H_+.
\end{equation}
\end{corollary}

\begin{proof}
Choose a common ramification $T=t^e$ clearing the rational exponents
for both chambers. The central valuation then has $\val(t)=1/e$.
Let $\mathbf w^{(0)}$ be the arrow coordinates of the $\theta_0$ system,
and set
$w_\epsilon^{(\delta)}=T^{-\delta}w_\epsilon^{(0)}
 =t^{-e\delta}w_\epsilon^{(0)}$ for $\epsilon\in E$.
For $l=\partial^*d$, the equality
$\sum_{\epsilon\in E}l_\epsilon=\kappa\cdot d$ gives
\[
 (\mathbf w^{(\delta)})^l
 =T^{-\delta\kappa\cdot d}(\mathbf w^{(0)})^l
 =T^{(\theta_0-\delta\kappa)\cdot d}
 =t^{e\theta_\delta\cdot d}.
\]
The homogeneous linear relations are preserved, so this scaling is an
isomorphism of the generic polynomial Gale algebras for $\theta_0$ and
$\theta_\delta$. Proposition~\ref{geo:rees-factor} selects the factors
whose arrow valuations in the $\theta_0$ system exceed $\delta$.
For $\delta_-$ it selects every solution, because every particle,
hence every arrow, has nonnegative valuation. For $\delta_+$ it
selects precisely the core: the frame arrows require every particle
to have positive valuation, and then
\eqref{geo:valuation-gap} makes every arrow valuation greater than
$\delta_+$. The reverse implication follows again from the frame
arrows. The finite free models in Propositions~\ref{geo:finite} and
\ref{geo:rees-factor} transport these generic characters to their
special fibers, giving \eqref{geo:chamber-identities}.
\end{proof}

\section{Separating the core and attached factors}\label{geo:sec-splitting}

A square deformation separates the core and attached equations.

\subsection{A completion lemma over a one-dimensional generic base}

Let $K$ be a characteristic-zero field, and let
$F_1,\ldots,F_N,h\in K[s,T,z_1,\ldots,z_N]$.
Set
\[
 A_0=K[s,T,\mathbf z,h^{-1}]/((F_1,\ldots,F_N):T^\infty).
\]
Suppose $A_0/TA_0$ is finite over $K[s]$. Put
\[
 R=K[s][[T]],\qquad S=R[T^{-1}],\qquad
 A'=A_0\otimes_{K[s,T]}R,
 \qquad B=\varprojlim_j A_0/T^jA_0.
\]
The ring here is $K[s][[T]]$, in which the degrees in $s$ of successive
coefficients may be unbounded.

\begin{lemma}\label{geo:completion-lemma}
The algebra $B$ is finite over $R$, and $A'\to B$ is a surjective
flat map selecting a direct factor. After inverting $T$,
$B[T^{-1}]$ is finite locally free over the connected regular
one-dimensional ring $S$. If a finite group acts on the equations,
preserves the localization defining $A_0$, and fixes the parameters,
its characters on the fibers of $B[T^{-1}]$ at $s=0$ and $s=1$ agree.
\end{lemma}

\begin{proof}
The ring $R$ is the $T$-adic completion of $K[s,T]$, and
$A'/T^jA'\simeq A_0/T^jA_0$ for every $j\geq1$. Thus $B$ is the
$T$-adic completion of the Noetherian algebra $A'$.
Lift finitely many $K[s]$-module generators of $A_0/TA_0$.
Successive reduction modulo $T$ expresses every element of $B$ as
an $R$-linear combination of these lifts. They lie in $A'$, so the
completion map $A'\to B$ is surjective. It is flat by Noetherian
completion. As in \eqref{geo:actual-factor}, its kernel is a finitely
generated idempotent ideal.

$T$ belongs to the Jacobson radical of $R$, since $1-Tf$ has a
power-series inverse for every $f\in R$. Every maximal ideal is
therefore $(T,g(s))$ for an irreducible $g\in K[s]$. It is generated
by two elements and contains the prime chain
$(0)\subset(T)\subset(T,g(s))$, so its local ring is regular of
dimension two. Thus $R$ is regular, and every prime avoiding $T$
has height at most one. The localization $S$ is a
regular integral domain of dimension one (the prime $(s)$ survives),
and is connected. On inverting $T$, the saturation disappears.
Thus $B[T^{-1}]$ is a direct factor of the coordinate algebra of
the original square system,
\[
 S[\mathbf z,h^{-1}]/(F_1,\ldots,F_N).
\]

Let $\mathfrak q$ be a maximal ideal of $B[T^{-1}]$ and put
$\mathfrak p=\mathfrak q\cap S$. Finiteness makes $\mathfrak p$
maximal and the residue extension finite. If $\mathfrak P$ is the
corresponding prime of $S[\mathbf z,h^{-1}]$, then
\[
 D=(S[\mathbf z,h^{-1}])_{\mathfrak P}
\]
is a regular local ring of dimension $N+1$: the base $S_{\mathfrak p}$
is a DVR, and the closed fiber is an $N$-variable polynomial ring
localized at a maximal ideal with finite residue extension. Localizing
the direct factor identifies its local ring with
$D/(F_1,\ldots,F_N)$. Let $\pi$ be a uniformizer of
$S_{\mathfrak p}$. Finiteness over $S$ makes
$D/(F_1,\ldots,F_N,\pi)$ an Artinian local ring; it is nonzero because
all these elements belong to the maximal ideal of $D$.
Thus $F_1,\ldots,F_N,\pi$ is a system of parameters in the regular
local ring $D$, hence a regular sequence. In particular, $\pi$ is a
nonzerodivisor on $D/(F_1,\ldots,F_N)$. Applying this at
every maximal point proves torsion-freeness over $S$. A finite
torsion-free module over each DVR $S_{\mathfrak p}$ is free, proving
local freeness.

Choose a finite splitting-field extension $K'/K$. Its base change is
$K'[s][[T]][T^{-1}]$, which is a domain. The finite-group isotypic
projectors give finite projective modules of constant rank on this
connected base. Coefficientwise evaluation $s=c$ sends $S$ to
$K((T))$. Thus the ranks, and hence the characters at $c=0,1$, are
equal. The equality descends from the splitting field.
\end{proof}

\subsection{The coupled equations and their selected factor}

Fix $r,l\geq0$ with $r+l=k$. Give $r(a,b)$ particles the core labels
$x_i,y_j$ and the remaining $l(a,b)$ particles the attached labels
$u_\alpha,v_\beta$. The group preserving these labels is
$G_r\times G_l$. Introduce $s$ and consider
\begin{align}
 x_i^p\prod_j(x_i-y_j)^m\prod_\beta(sx_i-v_\beta)^m&=T^b,
       \label{geo:coupled-x}\\
 (-y_j)^q\prod_i(x_i-y_j)^m\prod_\alpha(u_\alpha-sy_j)^m&=T^a,
       \label{geo:coupled-y}\\
 u_\alpha^p\prod_\beta(u_\alpha-v_\beta)^m
                 \prod_j(u_\alpha-sy_j)^m&=T^b,
       \label{geo:coupled-u}\\
 (-v_\beta)^q\prod_\alpha(u_\alpha-v_\beta)^m
                 \prod_i(sx_i-v_\beta)^m&=T^a.
       \label{geo:coupled-v}
\end{align}
Each mixed factor is changed in both of its endpoint equations.
At $s=1$ this is the original system. At $s=0$ the attached
system has parameters
\begin{equation}\label{geo:shifted-framing}
 (p',q')=(p+mrb,q+mra),\qquad p'a-q'b=1.
\end{equation}
Its nonzero-center sign is unchanged:
\[
 (-1)^{bq'+mab(l-1)}
      =(-1)^{bq+mab(k-1)}=\sigma_k.
\]
In particular, the attached sector at the decoupled endpoint is
the intrinsic attached sector for this shifted framing.

Let $I$ be the equation ideal and localize its $T$-saturation at
\begin{align}
 h={}&\left(\prod_\alpha u_\alpha\prod_\beta v_\beta\right)
       \left(\prod_{i,\beta}(sx_i-v_\beta)
             \prod_{\alpha,j}(u_\alpha-sy_j)\right)
       \prod_iP_k(x_i)\prod_jP_k(y_j).
       \label{geo:selector}
\end{align}
An empty product is one. The closed points of the special support of
this localized algebra satisfy
\begin{equation}\label{geo:special-support}
 x_i=y_j=0,\qquad u_\alpha,v_\beta\in\{P_k=0\}.
\end{equation}

Indeed, $T$ is a nonzerodivisor after saturation, so every closed
special point lies in the closure of the locus $T\neq0$. Taking a curve
through that point in a horizontal irreducible component and
normalizing produces a DVR specialization. All affine coordinates
and $s$ are integral, and $h$ is a unit. Partition the nonzero
residues separately in the core and attached families. For any
one cluster, multiply its first-color equations and divide by its
second-color equations. Internal differences cancel and all other
factors are units, including the mixed factors selected by $h$.
The cluster is therefore balanced. All attached coordinates are
nonzero, and the remaining zero core is also balanced.

If a core cluster of charge $i(a,b)$ has center $c$ and an
attached cluster of charge $j(a,b)$ has center $d$, their combined
contribution to the relevant quotient is
\[
 \frac{(sc-d)^{mabij}}{(d-sc)^{mabij}}=(-1)^{mabij}.
\]
Its reciprocal is the same sign. Interactions within one family
give the identical sign. Thus the calculation of
\eqref{geo:center-polynomial} applies unchanged: every nonzero
center lies in $\{P_k=0\}$, independently of $s$.
The factors $P_k(x_i),P_k(y_j)$ in \eqref{geo:selector} exclude
such centers from the core, proving \eqref{geo:special-support}.

The special algebra is finitely generated over $\C$. By the
Nullstellensatz, \eqref{geo:special-support} holds modulo its
nilradical. On this reduced support, the denominator $h$ is independent
of $s$ and takes only finitely many nonzero constant values: the mixed
factors reduce to $-v_\beta$ and $u_\alpha$, and the core factors to
$P_k(0)$. Thus every particle coordinate and $h^{-1}$ satisfies a monic
polynomial with constant coefficients modulo the nilradical, and is
integral there over $\C[s]$. The special algebra is Noetherian, so its
nilradical is nilpotent. Raising a monic equation modulo that
nilradical to a sufficiently high power proves integrality in the
full algebra. Since it has finitely many generators, it is finite
over $\C[s]$.

Lemma~\ref{geo:completion-lemma} now applies. After inverting $T$,
its fibers at $s=0,1$ are the full sectors with positive-valued core
and zero-valued attached coordinates. Indeed, saturation disappears
after $T$ is inverted. At either endpoint, take a full Artin factor
with these valuations, after a finite complete valued-field extension.
Every particle multiplication operator is a scalar of nonnegative
valuation plus a nilpotent operator, and hence satisfies a power of a
monic linear polynomial over the valuation ring. The denominators in
\eqref{geo:selector} have unit residues, so their inverse operators
are integral as well. The commutative operator algebra they generate
over the valuation ring is finite and complete. The homomorphism from
the localized saturated algebra is therefore $T$-adically continuous
and extends to $B$, placing the entire Artin factor in its idempotent
summand. Conversely, finiteness of $B$ over $R$ makes every generic
endpoint residue point integral over the valuation ring;
\eqref{geo:special-support} forces exactly the stated core and attached
valuations. Exactness of Noetherian completion on finite modules
identifies $B/(s-c)B$ with the completion of $A_0/(s-c)A_0$.
Thus the endpoint fibers select precisely these full local factors,
and Lemma~\ref{geo:completion-lemma} gives equality of their characters.

\subsection{Independent unit parameters and the tensor product}

At the decoupled endpoint, the core right sides are
$u_AT^b$ and $u_BT^a$, where
\begin{equation}\label{geo:core-units}
 u_A=V^{-m},\qquad u_B=U^{-m},\qquad
 U=\prod_\alpha u_\alpha,\quad V=\prod_\beta(-v_\beta).
\end{equation}
These are two $G_l$-invariant units in the full attached algebra.
Replace them first by independent unit parameters.

For the general graph above and an integer $h\geq1$, let
$R_0=\C[u_1^{\pm1},\ldots,u_h^{\pm1}]$ and let
$\chi:L\to R_0^*$ be a lattice character with Laurent monomial
values. Assume $G$ fixes the unit parameters and preserves $\chi$.
Replace \eqref{geo:rees-binomial} by
\[
 \mathbf w^{l_+}-\chi(l)t^{e\theta\cdot d}\mathbf w^{l_-}.
\]
Since the lattice $N=\Z^E/L$ is free, $\chi$ extends to a character of $\Z^E$.
A diagonal change by these arrow units identifies the twisted
lattice/Rees ideal with the scalar extension of the untwisted
one. Its initial ideal is still $J_\theta R_0[\mathbf w]$.
Leave the residual linear forms in the original $\mathbf w$
coordinates. The special section is exactly $H_\theta\otimes R_0$.

Let $I^h_{\theta,\chi}$ denote the twisted Rees ideal. Complete
$R_0[t,\mathbf w]/I^h_{\theta,\chi}$ at $(t,\mathbf w)$ and then
divide by the original linear forms; denote the result by
$S_{\theta,\chi}$. The completion is Noetherian, and the image of
$(t,\mathbf w)$ lies in its Jacobson radical. Untwisting and flatness of
completion show that $t$ is regular before the section. Modulo $t$,
the ring is the arrow-adic completion of
$R_0[\mathbf w]/J_\theta$. Scalar extension of
\eqref{geo:shelling-basis} and flatness of this completion make the
$\ell_j$ regular there. Every maximal ideal contains $t$ and the
$\ell_j$, so local permutability of regular sequences makes $t$
regular after the section. Its quotient modulo $t$ is
$H_\theta\otimes_\C R_0$, whose arrow ideal is nilpotent. Thus the
completion is also $t$-adic. Lift a $\C$-basis of $H_\theta$;
successive reduction modulo $t$ proves generation over $R_0[[t]]$,
and cancellation of $t$ in a relation, followed by separatedness,
proves independence. Averaging the lift of the basis map
$H_\theta\to S_{\theta,\chi}$ over the finite group preserves its
reduction modulo $t$. The same lifting argument therefore gives
\begin{equation}\label{geo:unit-free}
 S_{\theta,\chi}\simeq H_\theta\otimes_\C R_0[[t]]
 \quad\text{as equivariant modules}.
\end{equation}
The completion map from
$R_0[[t]][\mathbf w]/(I^h_{\theta,\chi},\ell_1,\ldots,\ell_n)$
is surjective, since the basis lifts and their coefficients already
lie in this algebra. It is flat by Noetherian completion, so its
finitely generated kernel is generated by an idempotent. Both this
product decomposition and \eqref{geo:unit-free} survive arbitrary
base change.

Choose a common ramification $T=t^e$ and put
$\mathcal O=\C[[t]]$, $K=\C((t))$, and
$R_0=\C[u_A^{\pm1},u_B^{\pm1}]$. For a core of charge
$r(a,b)$ with $r\geq1$, use its positive chamber.
The relevant character is
\[
 \chi(\partial^*d)=
 u_A^{\sum_i(d_{A_i}-d_\infty)}
 u_B^{-\sum_j(d_{B_j}-d_\infty)}.
\]
The inverse exponent at the second-color vertices comes from the
head-minus-tail incidence convention. At a valued specialization
where $u_A,u_B$ are valuation-ring units, their valuations are zero,
so the cluster quotient and the numerical gap
\eqref{geo:valuation-gap} remain valid. The scaling in
Corollary~\ref{geo:chambers} then identifies the generic positive
factor with the generic core of this two-unit system.
The full-factor argument in Proposition~\ref{geo:rees-factor} applies
to these unit specializations as well. Indeed, specialize the parameters
in the units of a finite complete valuation-ring extension. In a full
local factor with positive arrow valuations, the arrow multiplication
operators generate a finite algebra over that valuation ring and are
topologically nilpotent. Evaluation therefore extends continuously to
the universal completion. Conversely, the arrows in this completion
remain topologically nilpotent after base change. Its specialized
idempotent consequently selects exactly the full positive local factors.
Denote the universal positive completion by $\mathcal U$; for $r=0$, put
$\mathcal U=R_0[[t]]$. Equation~\eqref{geo:unit-free} and
Corollary~\ref{geo:chambers} give
\[
 \mathcal U\simeq\cC_r^{p,q}\otimes_\C R_0[[t]]
 \qquad\text{as equivariant modules}.
\]

Let $\mathcal D$ be the finite free attached model for the shifted framing
\eqref{geo:shifted-framing}, and set $D_K=\mathcal D[t^{-1}]$.
For $l=0$, take $\mathcal D=\mathcal O$, so $U=V=1$.
Its particle coordinates have nonzero residues, so they and the
products $U,V$ are units in $\mathcal D$. Completeness of this finite
$\mathcal O$-algebra makes the substitution
\eqref{geo:core-units} a continuous homomorphism
$R_0[[t]]\to\mathcal D$. Form
\[
 \mathcal E=\mathcal U\otimes_{R_0[[t]]}\mathcal D.
\]
This is finite free over $\mathcal O$, with
\begin{equation}\label{geo:core-tensor-model}
 \mathcal E\simeq\cC_r^{p,q}\otimes_\C\mathcal D
 \quad\text{as }(G_r\times G_l)\text{-equivariant }\mathcal O\text{-modules}.
\end{equation}
The substituted units are $G_l$-invariant, so $G_l$ fixes the
universal core basis and the action in
\eqref{geo:core-tensor-model} is the tensor-product action.

Now invert $t$. Let $A_K$ be the coordinate algebra over $D_K$ of
the core equations \eqref{geo:coupled-x}--\eqref{geo:coupled-y} at
$s=0$. The decoupled sector selected above is a direct factor of
$A_K$. The universal product decomposition commutes with base change
to $D_K$; the central-to-positive-chamber scaling therefore makes
$\mathcal E_K=\mathcal E[t^{-1}]$ another direct factor of $A_K$.
The algebra $A_K$ is finite over $D_K$: its right sides are units,
so it is a base change of the finite moment map over its target torus.
Let $\mathfrak n$ be the nilradical of $D_K$. The quotient
$D_K/\mathfrak n$ is a product of finite extensions of $K$, and
the images of $u_A,u_B$ have valuation zero in each field because
they come from units of $\mathcal D$: each unit and its inverse are
integral over $\mathcal O$, so their nonnegative valuations sum to zero.
Over each such field,
the unit-parameter full-factor argument above and the valuation gap identify
the base change of $\mathcal E_K$ with the full central core factor of the
decoupled equations. Thus the idempotents defining these two factors
agree modulo $\mathfrak n A_K$. That ideal is
nilpotent, and idempotents in a commutative ring lift uniquely across
nilpotent ideals. Indeed, if two idempotents $e,f$ agree modulo a
nilpotent ideal, then $e(1-f)$ and $f(1-e)$ are nilpotent idempotents.
They vanish, giving $e=f$. The two factors therefore agree over $D_K$,
including all attached and core nilpotents.

The finite free equivariant model $\mathcal D$ has the same $G_l$-character
as its special fiber $\cD_l^{p+mrb,q+mra}$. Applying isotypic projectors
to \eqref{geo:core-tensor-model} gives, for $(g_r,g_l)\in G_r\times G_l$,
\[
 \operatorname{Tr}((g_r,g_l)\mid\mathcal E_K)
 =\operatorname{Tr}(g_r\mid\cC_r^{p,q})\,
  \operatorname{Tr}(g_l\mid\cD_l^{p+mrb,q+mra}).
\]
Lemma~\ref{geo:completion-lemma} transports this character to the
coupled sector at $s=1$. That sector is a direct factor of the finite
free horizontal model in Proposition~\ref{geo:finite}, so its generic
and special characters agree.

\begin{theorem}\label{geo:decomposition}
For every $k\geq0$ and every positive pair satisfying
\eqref{geo:bezout}, there is an isomorphism of ungraded
$G_k$-representations
\begin{equation}\label{geo:decomposition-formula}
 \cB_k^{p,q}\simeq
 \bigoplus_{r+l=k}
 \Ind_{G_r\times G_l}^{G_k}
 \left(\cC_r^{p,q}\otimes
             \cD_l^{p+mrb,q+mra}\right).
\end{equation}
\end{theorem}

\begin{proof}
For $k=0$, both sides are the trivial representation. Assume $k\geq1$.
In an original solution every coordinate has nonnegative valuation,
and every nonzero center cluster has balanced charge. Hence the
labels with zero residue, namely the positive-valuation core, have
counts $r(a,b)$ for some $r$, with
the remaining labels of counts $l(a,b)$. The resulting full
algebra factors are indexed by these subsets of the two label
sets. For one fixed subset their character is unchanged by
\eqref{geo:coupled-x}--\eqref{geo:coupled-v}, and the decoupled
calculation gives the tensor product above. The stabilizer of
the chosen subsets is $G_r\times G_l$. Summing over their
$G_k$-orbit is induction, and summing over $r$ exhausts every
full local factor. Equality of characters implies the stated
representation isomorphism in characteristic zero.
\end{proof}

\section{Finite zero schemes and Young characters}\label{hall:sec-young}

All representations in this section are ungraded.  For a partition
$\lambda=(\lambda_1,\ldots,\lambda_r)$ of $n$, write
$S_\lambda=S_{\lambda_1}\times\cdots\times S_{\lambda_r}\subseteq S_n$.
We call $\Ind_{S_\lambda}^{S_n}\mathbf1$ a Young permutation module.
For a product of symmetric groups, the same terminology means the
external tensor product of such modules.

\begin{lemma}\label{hall:young-zero-scheme}
Let $K$ be an algebraically closed field of characteristic zero, let
\[
 V=\bigoplus_{c=1}^t K^{n_c},\qquad
 G=\prod_{c=1}^t S_{n_c},
\]
and let $G$ act by permuting the coordinates in each summand.
Suppose that $F:V\longrightarrow V$ is a $G$-equivariant polynomial
map.  If $Z$ is a $G$-stable finite union of isolated local factors of
$F^{-1}(0)$, with their full Artin scheme structures, then
\begin{equation}\label{hall:young-decomposition}
 \mathcal O(Z)\cong
 \bigoplus_{\lambda^{(c)}\vdash n_c}
 m_{\lambda^{(1)},\ldots,\lambda^{(t)}}
 \Ind_{\prod_c S_{\lambda^{(c)}}}^{G}\mathbf1,
 \qquad m_{\lambda^{(1)},\ldots,\lambda^{(t)}}\in\N.
\end{equation}
\end{lemma}

\begin{proof}
Put $N=\sum_c n_c$. If $N=0$, the selected scheme is empty or a point,
giving the zero or trivial representation. Assume $N>0$.
Introduce $N$ parameters $t_{c,j}$ and the
polynomials
\[
 P_c(z)=\sum_{j=0}^{n_c-1}t_{c,j}z^j.
\]
The equations
\begin{equation}\label{hall:universal-perturbation}
 F_{c,i}(x)+P_c(x_{c,i})=0
 \qquad(1\le c\le t,\ 1\le i\le n_c)
\end{equation}
are equivariant, with trivial $G$-action on the parameter space
$\mathcal T=\mathbb A^N_K$.  We prove first that a nonempty Zariski
open subset of $\mathcal T$ gives finite reduced zero schemes.

Stratify $V$ by the equality partitions of the coordinates within
each color.  On one such stratum, the distinct values in color $c$
are $z_{c,1},\ldots,z_{c,d_c}$, with multiplicities
$m_{c,1},\ldots,m_{c,d_c}$.  Equalities between different colors do
not change this partition.  The stratum is smooth of dimension
$d=\sum_c d_c$, and the stabilizer of each of its points is
$H=\prod_{c,l}S_{m_{c,l}}$.

Keep one equation from \eqref{hall:universal-perturbation} for each
equality block.  The other equations in that block agree by
equivariance.  Evaluation of a polynomial of degree at most
$n_c-1$ at the $d_c$ distinct values is surjective.  Thus the
derivative of these $d$ equations in the parameter directions is
surjective everywhere.  Their incidence variety in the stratum
times $\mathcal T$ is smooth of dimension $N$.  On each component
dominating $\mathcal T$, its projection is generically finite and
generically \mbox{\'etale}.  Its non-\'etale locus has dimension at
most $N-1$.  A nondominating component also has image closure of
dimension at most $N-1$.

Let $R$ be the Jacobian of the block equations in the $d$
block-constant directions.  The tangent equation of the incidence
is $R\,\delta z+E_z\,\delta t=0$, where $E_z$ is the surjective
evaluation map.  The projection differential is invertible exactly
when $R$ is invertible.  Consequently the parameters admitting a
solution on this stratum with singular $R$ are contained in a
proper closed subset of $\mathcal T$.

At each point of the stratum, the full Jacobian is an endomorphism
of the $H$-module $V$.  This module decomposes into the block-constant
subspace and one sum-zero standard module for each repeated equality block.
The standard modules belong to distinct factors of $H$ and cannot
mix.  On the standard module of a block of size $m_{c,l}>1$, the
Jacobian is a scalar $\lambda_{c,l}$.  Explicitly, within the
block it is the difference of the common diagonal and common
off-diagonal matrix entries; matrix blocks joining distinct
equality blocks have constant entries and kill sum-zero vectors.
Hence
\begin{equation}\label{hall:jacobian-blocks}
 \det\operatorname{Jac}(F+P)
 =\det R\prod_{c,l:m_{c,l}>1}
                  \lambda_{c,l}^{m_{c,l}-1}.
\end{equation}
If $r_c$ blocks of color $c$ are repeated, then $d_c+r_c\le n_c$.
Hermite interpolation therefore prescribes independently the
values of $P_c$ at every block and its first derivative at every
repeated block.  Indeed the corresponding kernel consists of
polynomials divisible by
\[
 \prod_{m_{c,l}=1}(z-z_{c,l})
 \prod_{m_{c,l}>1}(z-z_{c,l})^2,
\]
of degree $d_c+r_c$.  Variation of the derivative changes
$\lambda_{c,l}$ while leaving the block equations fixed.  Inside
the incidence variety, each condition $\lambda_{c,l}=0$ is
therefore a divisor, if nonempty.  Its image closure has dimension
at most $N-1$.

There are finitely many equality partitions.  Removing all the
bad image closures just described leaves a nonempty open subset
$\mathcal T^\circ$.  At a parameter in this subset, every zero
has invertible full Jacobian by \eqref{hall:jacobian-blocks}.
Its affine zero scheme is consequently reduced and
zero-dimensional, hence finite.

Choose a parameter vector whose line through the origin is not
contained in $\mathcal T\setminus\mathcal T^\circ$, and write
the resulting perturbation as
\[
 F^s_{c,i}(x)=F_{c,i}(x)+s\,p_c(x_{c,i}).
\]
Over $K((s))$ its complete zero scheme is finite and geometrically
reduced.  To isolate $Z$, take its idempotent in
$K[x]/(F)$ and average a polynomial lift over $G$.  The resulting
invariant polynomial $g$ satisfies
$(K[x]/(F))[g^{-1}]=\mathcal O(Z)$.  Set
\[
 A=K[[s]][x,g^{-1}]/(F^s),\qquad
 \widehat A=\varprojlim_j A/s^jA.
\]
Its special fiber is exactly $\mathcal O(Z)$.  Lifts of a finite
basis of that fiber generate $\widehat A$ over $K[[s]]$:
successively reduce an element modulo $s,s^2,\ldots$ and collect
the resulting coefficients as power series.

At each point $x_0$ of $Z$, the $N+1$ elements
$F^s_1,\ldots,F^s_N,s$ form a parameter system in the regular
local ring $K[[s,x-x_0]]$, because their common quotient is
the original finite local algebra.  They form a regular sequence.
In particular $s$ is a nonzerodivisor after quotienting by the
$N$ deformed equations.  The $s$-adic completion is the product
of these completed local factors: the inverse image of the
radical of $A/sA$ has a power contained in $sA$, and the
Chinese remainder theorem identifies the corresponding
cofinal completions.  It follows that $\widehat A$ is finite
torsion-free, hence finite free, over the DVR $K[[s]]$.

The completion map $A\to\widehat A$ is flat and is also
surjective, since the chosen finite lifts and all their
$K[[s]]$-coefficients already lie in $A$.  Its kernel $J$ is
finitely generated and satisfies $J/J^2=0$.  A finitely
generated idempotent ideal is generated by an idempotent, so
$\widehat A$ is a direct factor of $A$.  After inverting
$s$, it is therefore a reduced direct factor of the full
deformed polynomial zero algebra.

The group $G$ acts over $K[[s]]$.  For every irreducible
$G$-module $E$, the multiplicity module
$\Hom_G(E,\widehat A)$ is a direct summand of a finite free
$K[[s]]$-module and is free.  Its special and generic ranks
agree.  Over an algebraic closure of $K((s))$, the generic
algebra is the function algebra of a finite $G$-set of
coordinate tuples.  The stabilizer of each tuple is the product
of the symmetric groups on its equal-coordinate blocks.
Decomposing this set into orbits and using equality of characters
between the two fibers proves \eqref{hall:young-decomposition}.
\end{proof}

Regular equivariant deformations and their permutation representations
were studied in \cite[Corollary~6.2.8 and Section~8.1]{Rimmer95}.
The proof above gives polynomial perturbations with separate degree
bounds for each color and retains the selected full local factors.

For an alphabet $\alpha$, put $p_r(\alpha)=\sum_i\alpha_i^r$ for $r\ge1$.
The complete homogeneous symmetric function $h_j(\alpha)$ is the
sum of all monomials of degree $j$, and the elementary symmetric
function $e_j(\alpha)$ is the sum of the squarefree monomials of
degree $j$, with $h_0=e_0=1$.  For a partition $\lambda$, write
\[
 p_\lambda=\prod_i p_{\lambda_i},\qquad
 h_\lambda=\prod_i h_{\lambda_i},\qquad
 e_\lambda=\prod_i e_{\lambda_i}.
\]

For a finite $S_n$-representation $E$, its Frobenius characteristic
is
\[
 \ch E=\frac1{n!}\sum_{\sigma\in S_n}
       \operatorname{tr}(\sigma\mid E)\,p_{\lambda(\sigma)},
\]
where $\lambda(\sigma)$ records the cycle lengths of $\sigma$.
We use the analogous two-alphabet characteristic for $S_A\times S_B$.
It sends a Young permutation module to $h_\lambda h_\mu$.  Indeed
\[
 \sum_{n\ge0}h_nz^n
 =\prod_i(1-\alpha_i z)^{-1}
 =\exp\left(\sum_{r\ge1}\frac{p_rz^r}{r}\right)
\]
identifies $h_n$ with the cycle-index average of the trivial
$S_n$-character.  For induced external tensor products,
regrouping the character average by the preserved ordered
packets makes the Frobenius characteristics multiply.
These two observations give the asserted Young-module formula.
Let
$\iota=\omega_\alpha\omega_\beta$ be the involution in the two
alphabets determined by $\omega(h_j)=e_j$.  Equivalently,
$\omega(p_j)=(-1)^{j-1}p_j$, so it is tensoring the
representation with the two sign representations.
For a product $W$ of symmetric groups, let $\sgn_W$ be the product
of their sign characters.  For a $W$-representation $E$, write
\[
 E^{\sgn_W}=\{u\in E:wu=\sgn_W(w)u\text{ for every }w\in W\}
\]
for its sign-isotypic subspace.  Since $\sgn_W$ is one dimensional,
$\dim E^{\sgn_W}=\dim\Hom_W(\sgn_W,E)$.

Apply Lemma~\ref{hall:young-zero-scheme} to the attached factor of
the Gale equations over an algebraic closure of $\C((T))$.
The source and the target have the same natural particle action
of $G_k=S_{ka}\times S_{kb}$.  Finite flatness in
Proposition~\ref{geo:finite} then transfers its character to the
special fiber.  We obtain
\begin{equation}\label{hall:attached-young}
 \ch\cD_k^{p,q}
   =\sum_{\lambda\vdash ka,\,\mu\vdash kb}
     n_{\lambda\mu}^{p,q}\,
     h_\lambda(\alpha)h_\mu(\beta),
 \qquad n_{\lambda\mu}^{p,q}\in\N.
\end{equation}

\section{A polynomial Harder--Narasimhan decomposition}\label{hall:sec-hn}

The polynomial factorization below is the shuffle form of the
Chow--Hall Harder--Narasimhan decomposition and destabilizing-product
quotient of \cite[Theorems 6.2 and 8.1]{FR18}.  Its separated-center
proof is adapted from \cite[Sections 3.1--3.2]{OpenAI26}.

Let $I$ be a finite set, and let $a_{ij}\in\N$ be an arrow
matrix, allowing loops.  For $d\in\N^I$ put
\[
 S_d=\Q[x_{i,\alpha}:i\in I,\ 1\le\alpha\le d_i]
                ^{\prod_iS_{d_i}},\qquad
 \chi(d,e)=\sum_i d_ie_i-\sum_{i,j}a_{ij}d_ie_j.
\]
Every variable has polynomial degree one.  If $f\in S_d$ and
$g\in S_e$, define
\begin{equation}\label{hall:shuffle}
 f*g=\sum_{\text{shuffles}}f(x)g(y)
       \prod_{i,j}\prod_{\alpha=1}^{d_i}
                       \prod_{\beta=1}^{e_j}
       (y_{j,\beta}-x_{i,\alpha})^{a_{ij}-\delta_{ij}}.
\end{equation}
There is one summand for each partition of the variables of
every color into the two ordered packets of sizes $d_i,e_i$.
Only equal-color collisions can create poles, and each possible
pole is simple.  Pair the summands assigning the two colliding
variables to opposite packets.  Their residues cancel.  Clearing
the product of the distinct collision factors shows that
\eqref{hall:shuffle} is a polynomial.  Expanding three ordered
packets proves associativity.  Its degree is
\begin{equation}\label{hall:shuffle-degree}
 \deg(f*g)=\deg f+\deg g-\chi(d,e)
\end{equation}
for homogeneous inputs whose product is nonzero.

For the zero dimension vector, $S_0=\Q$, with its usual unit.
Choose additive maps $c,\eta:\Z^I\to\Q$, with
$c(e_i)>0$ for every coordinate vector, and set
$\mu(d)=\eta(d)/c(d)$ for $d\ne0$.  For $d\ne0$, define
\begin{equation}\label{hall:unstable-ideal}
 I_d^\mu=\sum_{\substack{u+v=d,\ u,v\ne0\\\mu(u)>\mu(d)}}S_u*S_v,
 \qquad B_d^\mu=S_d/I_d^\mu.
\end{equation}
The sum is an ordinary homogeneous ideal of $S_d$.  Indeed a
symmetric multiplier, restricted to the two packets, is a
finite sum of tensors in $S_u\otimes S_v$, each of which can
be absorbed into the shuffle inputs.  Common translation of
all particle coordinates preserves $I_d^\mu$, since every
kernel factor is a difference.

\begin{theorem}\label{hall:hn}
Choose homogeneous linear sections $B_d^\mu\to S_d$ for $d\ne0$.
Ordered shuffle multiplication gives an isomorphism of vector spaces
\begin{equation}\label{hall:hn-decomposition}
 \bigoplus_{\substack{d^1+\cdots+d^s=d\\
                     \mu(d^1)>\cdots>\mu(d^s)}}
 B_{d^1}^\mu\otimes\cdots\otimes B_{d^s}^\mu
       \ \xrightarrow{\ \sim\ } S_d.
\end{equation}
All parts $d^i$ in this sum are nonzero; the empty list
represents the unit when $d=0$.
A tensor of polynomial degrees $j_1,\ldots,j_s$ on the left
has degree $\sum_i j_i-\sum_{i<l}\chi(d^i,d^l)$ on the right.
\end{theorem}

\begin{proof}
Surjectivity follows by induction on $|d|=\sum_i d_i$.
By \eqref{hall:unstable-ideal}, any polynomial is a section
representative plus a sum of products with
$\mu(u)>\mu(d)>\mu(v)$.  Apply the induction hypothesis to
the two smaller packets.  Draw each resulting list as a
polygonal path with successive increments
$(c(d^i),\eta(d^i))$.  Whenever adjacent slopes are
nondecreasing, combine their product and decompose it by the
lower-particle induction.  A decreasing list lies above the
chord of its endpoints, and that chord lies above the old
two-segment path.  Thus each replacement weakly raises the
whole path.  If the path is unchanged, the old slopes were
equal and the replacement has one segment, so the number
of segments decreases.

The two packets being combined never make up the entire
list.  The original unstable cut lies strictly above the
total endpoint chord, and every subsequent path remains
above that cut.  A whole list consisting of two
nondecreasing slopes would lie below the total chord,
a contradiction.  Thus lower-particle induction is valid
at every replacement.  There are only finitely many
ordered lists of nonzero subvectors summing to $d$.
The path order, followed by decreasing segment count
in the equality case, proves termination.  Its terminal
lists have strictly decreasing slopes, proving
surjectivity.

For injectivity, fix a decreasing target list
$R=(r_1,\ldots,r_q)$.  Partition the variables into these
packets, translate all variables in packet $j$ by an
independent center $z_j$, and pass to the quotient
$B_{r_j}^\mu$ in every packet.  This gives a polynomial map
\begin{equation}\label{hall:center-restriction}
 S_d\longrightarrow
 \left(\bigotimes_j B_{r_j}^\mu\right)[z_1,\ldots,z_q].
\end{equation}
To analyze its value on a rational shuffle expression,
extend scalars to $\Q(z_1,\ldots,z_q)$ and complete in
nonnegative internal polynomial degree.  A difference
between distinct target packets has nonzero constant
term $z_j-z_i$ and is invertible in this completion.
The original polynomial map still takes values in the
uncompleted tensor quotient.

Consider a decreasing source list $D=(d_1,\ldots,d_p)$.
Group its shuffle assignments by the full intersection
dimension vectors $d_{ij}$ of source packet $i$ with
target packet $j$.  The row sums are $d_i$ and column
sums are $r_j$.  Taylor coefficients of the source
polynomials and the cross-target kernels are symmetric
within every intersection packet.  In each internal
degree they belong to $\bigotimes_{i,j}S_{d_{ij}}$.
Expand them into finite sums of pure tensors and absorb
these tensors into the intersection-packet inputs.
Inside target $j$, the remaining sum is the
iterated shuffle product in source order.

Write $u_{hj}=\sum_{i\le h}d_{ij}$.  If $u_{hj}\ne0$ and
$\mu(u_{hj})>\mu(r_j)$, then $r_j-u_{hj}\ne0$.
Associativity groups the internal product into its prefix and
suffix; it lies in $I_{r_j}^\mu$ and vanishes.  This is legitimate
coefficient by coefficient because that subspace is
an ordinary ideal.  Consequently every surviving
assignment satisfies
\begin{equation}\label{hall:prefix-bounds}
 \eta(u_{hj})\le\mu(r_j)c(u_{hj}),\qquad
 0\le c(u_{hj})\le c(r_j).
\end{equation}
At fixed total charge $C$, maximize $\sum_j\mu(r_j)t_j$
under $0\le t_j\le c(r_j)$ and $\sum_jt_j=C$.
If $j<l$, $t_j<c(r_j)$, and $t_l>0$, moving
$\min\{c(r_j)-t_j,t_l\}$ from $t_l$ to $t_j$
strictly increases the sum.  Iterating fills the higher-slope
packets first, giving the unique maximum, the height of the
target polygon at horizontal coordinate $C$.  Apply this bound
with $t_j=c(u_{hj})$.  Summing
\eqref{hall:prefix-bounds} therefore puts every source
breakpoint below the target polygon.  Concavity of
the target puts the entire source path below it.
Thus a source polygon not pointwise at most the
target polygon has zero restriction.

If two polygon functions agree, their strictly
decreasing slopes and segment lengths agree in
order.  At the first breakpoint, equality in the
capacity bound forces the first target packet
to be full and all later packets to be empty.
Since $0\le d_{ij}\le r_j$ componentwise and $c$ is
strictly positive on nonzero nonnegative vectors,
full or zero capacity forces the corresponding full
or zero dimension vector.  Repeating
shows $d_i=r_i$ and that the only surviving
intersection assignment is diagonal.  For this
assignment, \eqref{hall:center-restriction} is the
tensor of translated section representatives
multiplied by
\begin{equation}\label{hall:center-kernel}
 K_R=\prod_{1\le i<j\le q}\prod_{u,v\in I}
       \prod_{\alpha=1}^{(r_i)_u}\prod_{\beta=1}^{(r_j)_v}
 (z_j-z_i+x^{(j)}_{v,\beta}-x^{(i)}_{u,\alpha})
                                      ^{a_{uv}-\delta_{uv}}.
\end{equation}
This kernel is separately symmetric in every complete
target packet and has invertible scalar constant term
$\prod_{1\le i<j\le q}(z_j-z_i)^{-\chi(r_i,r_j)}$.  It is therefore
a unit on the completed tensor quotient, even when
that quotient has zero divisors.  The unique diagonal
assignment contributes with coefficient one.

Take a finite relation between the images of the
summands of \eqref{hall:hn-decomposition}.  Choose a
pointwise-minimal source polygon among the nonzero
terms and use its full list as the target.  All
incomparable or larger polygons vanish.  A strictly
smaller one is absent by minimality; equal polygons
with a different full list also vanish.  Cancel
\eqref{hall:center-kernel} from the remaining term.
The tensor of translated section representatives
is then zero.  Its vanishing in the completion
implies its vanishing before completion, since a
nonnegatively graded vector space injects into
the product of its graded pieces.  Common
translation is an automorphism of each
polynomial quotient, so inverse translation
kills the original tensor coefficient.  Remove
this list and repeat.  This proves injectivity.
The grading statement follows from
\eqref{hall:shuffle-degree}.
\end{proof}

For a nonnegatively graded vector space $V$ with finite-dimensional
graded pieces, write $\Hilb(V;t)=\sum_{j\ge0}(\dim V_j)t^j$,
taking dimensions over its stated ground field.
The elementary symmetric generators of $S_d$ give
\[
 \Hilb(S_d;t)=\prod_{i\in I}\prod_{j=1}^{d_i}(1-t^j)^{-1}.
\]
Theorem~\ref{hall:hn} gives, for $d\ne0$,
\[
 \begin{aligned}
 \Hilb(B_d^\mu;t)&=\Hilb(S_d;t)\\
 &\quad-\sum_{\substack{d^1+\cdots+d^s=d,\ s\ge2\\
                  d^i\ne0,\ \mu(d^1)>\cdots>\mu(d^s)}}
 t^{-\sum_{i<l}\chi(d^i,d^l)}
 \prod_{i=1}^s\Hilb(B_{d^i}^\mu;t).
 \end{aligned}
\]
Every part in this finite sum has smaller total dimension.
Induction therefore proves that $\Hilb(B_d^\mu;t)$ is rational.

Put $\langle d,e\rangle=\chi(e,d)-\chi(d,e)$, and introduce based
monomials with multiplication
\begin{equation}\label{hall:torus-product}
 X^dX^e=v^{\langle d,e\rangle}X^{d+e}.
\end{equation}
All series are completed by nonnegative dimension vectors;
each fixed dimension involves finitely many decompositions.
Coefficients belong to $\Q(v)$.  Define the full series and
the slope factors by
\[
 \mathcal S=\sum_d v^{\chi(d,d)}\Hilb(S_d;v^2)X^d,
 \qquad
 H_\rho=1+\sum_{\substack{d\ne0\\\mu(d)=\rho}}
 v^{\chi(d,d)}\Hilb(B_d^\mu;v^2)X^d.
\]
Theorem~\ref{hall:hn} gives
$\mathcal S=\prod_\rho^{\searrow}H_\rho$, with factors in
decreasing slope order.
Indeed
\begin{align*}
 &\chi(d+e,d+e)+2(i+j-\chi(d,e))\\
 &\hspace{12mm}=\chi(d,d)+2i+\chi(e,e)+2j+\langle d,e\rangle,
\end{align*}
which is precisely the weight prescribed by
\eqref{hall:torus-product}.  For any fixed total-dimension
cutoff, an ordered factorization by prescribed slopes is
unique: the unknown term of each smallest unresolved
dimension occurs linearly in its one prescribed factor,
and all other terms use smaller dimensions.

\section{The attached algebra and the two-input wall function}
\label{hall:sec-identification}

Fix an integer $m\ge1$, finite alphabets $\alpha=(\alpha_1,\ldots,\alpha_s)$ and
$\beta=(\beta_1,\ldots,\beta_t)$ and disjoint color sets
$I_A=\{A_1,\ldots,A_s\}$ and $I_B=\{B_1,\ldots,B_t\}$.
Take the quiver on $I=I_A\sqcup I_B$ with $m$ arrows from
each $B$-color to each $A$-color.  For its dimension vectors put
$A(d)=\sum_{i\in I_A}d_i$ and $B(d)=\sum_{j\in I_B}d_j$.
Its Euler form and skew pairing are
\begin{equation}\label{hall:bipartite-euler}
 \chi(d,e)=\sum_i d_ie_i-mB(d)A(e),\qquad
 \langle d,e\rangle=m\bigl(B(d)A(e)-A(d)B(e)\bigr).
\end{equation}
The skew form depends only on the two aggregate dimensions.
Define the commuting tags by
\[
 \alpha^{d_A}=\prod_{i=1}^s\alpha_i^{d_{A_i}},\qquad
 \beta^{d_B}=\prod_{j=1}^t\beta_j^{d_{B_j}}.
\]
They retain the color information when the based monomials are
projected to the rank-two aggregate lattice.

\subsection{Central factors and their two framed chambers}

Fix coprime $a,b>0$, and write $\gamma=(a,b)$.
The central character is $\theta_0=bA-aB$; use slope
$-\theta_0/(A+B)$ on the unframed quiver.
Let
\begin{equation}\label{hall:central-series}
 H(U;v)=1+\sum_{k\ge1}\ 
  \sum_{(A(d),B(d))=k(a,b)}
  v^{\chi(d,d)}\Hilb(B_d^\mu;v^2)\,
       \alpha^{d_A}\beta^{d_B}U^k.
\end{equation}
All monomials in this central sector commute.  The series
does not involve a choice of framing.

Choose $p,q>0$ with $pa-qb=1$.  Add a vertex $\infty$,
$p$ arrows from $\infty$ to each $A$-color, and $q$ arrows
from every $B$-color to $\infty$.  Restrict to framing
dimension one.

On framed dimension vectors set
\[
 \tau=A+B+d_\infty,\qquad \phi=pA-qB,
 \qquad \mu_\pm=\frac{-\theta_0\pm\epsilon\phi}{\tau}.
\]
Within any fixed finite dimension cutoff, choose a rational
$\epsilon>0$ small enough that different old slopes
$-\theta_0/\tau$ keep their order.  Group the new ordered
factors by their old slopes.  Uniqueness of the old
factorization identifies each such group with its old
factor.  In the old central sector, an unframed dimension
$k\gamma$ has $\phi/\tau=1/(a+b)$, whereas a framed
dimension $(l\gamma,1)$ has
$\phi/\tau=l/(l(a+b)+1)<1/(a+b)$.  Hence the positive
refinement puts the unframed factor before the framed
factors, and the negative refinement puts it after them.
In framing dimension one there can be only one framed
factor in a product.  If $W$ is the framing-degree-one
part of the old central factor, we obtain
\begin{equation}\label{hall:relative-hn}
 W=H\,T_{\rm after}=T_{\rm before}\,H.
\end{equation}

We verify that these are the chambers used in
Corollary~\ref{geo:chambers}.  In total dimension
$(k\gamma,1)$, a noncentral subset has a nonzero integer
value under $\theta_0$; its sign is unchanged for a
sufficiently small refinement.  A balanced unframed
subset $l\gamma$ has a larger $\mu_+$-slope than the
whole framed dimension, and is forbidden by
\eqref{hall:unstable-ideal}. The balanced subset has
$\kappa$-value $N_Ala-N_Blb=l(pa-qb)=l$.
This gives exactly the negative
value $-\delta l$ of the after character
$\theta_0-\delta\kappa$, with $\delta>0$.
For $\mu_-$ the sign is reversed, giving the before
character.  A framed proper subset has an unframed
complement, and their character values are opposite.
Thus every forbidden split agrees.  A common small
refinement exists in each finite cutoff, and enlarging
the cutoff changes none of the earlier forbidden
splits.  Equation~\eqref{hall:relative-hn} is therefore
a compatible identity of full formal series.

\subsection{The thin and colored polynomial quotients}

The thin-quiver quotient and Vandermonde comparison below are
algebraic versions of the presentation and alternation in
\cite[Sections 3.1--3.2, Lemma 3.8]{Franzen15}.
The cut products and the linear forms \eqref{geo:linear-forms} have
integer coefficients. Hence the cut algebra has the rational form
\[
 H_{\theta,\Q}=\Q[\mathbf w]/(J_\theta,\ell_1,\ldots,\ell_n),
 \qquad H_\theta=H_{\theta,\Q}\otimes_\Q\C.
\]
The particle actions preserve this form. Scalar extension preserves
graded dimensions and commutes with the sign projectors
$|W|^{-1}\sum_{w\in W}\sgn_W(w)w$, so it also preserves
sign-isotypic dimensions.
Fix a colored dimension $(d,1)$ with
$(A(d),B(d))=k(a,b)$, $k\ge1$, and replace each color $i$ by $d_i$
labeled particles.  Let $P$ be the polynomial ring in
these particles and the frame variable $x_\infty$,
let $W_d=\prod_i S_{d_i}$, and put
\[
 R=P^{W_d},\qquad
 \Delta_d=\prod_i\prod_{r<l}(x_{i,l}-x_{i,r}),\qquad
 \zeta(d)=\sum_i\binom{d_i}{2}.
\]
For the chosen chamber, let $J$ be the ideal in $P$
generated by all forbidden outgoing cut products
\[
 E_S=\prod_{e:S\to S^c}(x_{\mathrm{head}(e)}-x_{\mathrm{tail}(e)}).
\]
In thin dimension each split is a labeled subset,
so its sole shuffle term has kernel $E_S$ and product
image $E_SP$.  Thus the thin quotient of
\eqref{hall:unstable-ideal} is $P/J$.
Subtracting the common frame coordinate identifies it with
$H_{\theta,\Q}[x_\infty]$; setting $x_\infty=0$ gives
$H_{\theta,\Q}$.

Let $I$ denote the corresponding colored ideal in $R$.
For a forbidden split of $(d,1)$, let $e,f$ be its
unframed parts and fix its standard particle subset,
with the frame in the prescribed packet.
Alternating an arbitrary multiple of $E_S$
first within the two packets produces
$E_S\Delta_e\Delta_f$ times an arbitrary element of
$P^{W_e\times W_f}$.  Write
$\Delta_d=\Delta_e\Delta_fD_{e,f}$, where $D_{e,f}$
is the product of the same-color differences between
the two packets.  Alternating over the remaining
shuffles then gives the subspace spanned by
\[
 \Delta_d\sum_{\sigma\in W_d/(W_e\times W_f)}
       \sigma\left(\frac{E_S h}{D_{e,f}}\right),
 \qquad h\in P^{W_e\times W_f}.
\]
The sum is exactly the shuffle expression for that
split.  Normalizing the alternation operators only
multiplies it by nonzero rational scalars and does
not change the image.  Summing over the forbidden
splits yields
\begin{equation}\label{hall:alternation-isomorphism}
 J\cap P^{\sgn_{W_d}}=\Delta_d I,
 \qquad
 R/I\xrightarrow[\ \sim\ ]{\,\cdot\Delta_d\,}(P/J)^{\sgn_{W_d}}.
\end{equation}
The equality also proves surjectivity, since every
alternating polynomial is divisible by $\Delta_d$
with invariant quotient.  Exactness of averaging
in characteristic zero permits alternation after
passing to the quotient.

The frame variable does not occur in $\Delta_d$;
all cut products depend only on coordinate
differences.  Hence \eqref{hall:alternation-isomorphism}
commutes with setting $x_\infty=0$ after subtracting
it from every other coordinate.  The resulting
colored quotient is finite, because its sign
space is contained in the finite cut algebra.
Write the two Hilbert polynomials as $P_{\rm before}(d;t)$ and
$P_{\rm after}(d;t)$, corresponding respectively to $H_-$ and $H_+$.
Then
\begin{equation}\label{hall:hilbert-alternation}
 \begin{aligned}
 \Hilb\bigl(H_-^{\sgn_{W_d}};v^2\bigr)
       &=v^{2\zeta(d)}P_{\rm before}(d;v^2),\\
 \Hilb\bigl(H_+^{\sgn_{W_d}};v^2\bigr)
       &=v^{2\zeta(d)}P_{\rm after}(d;v^2).
 \end{aligned}
\end{equation}
For the pure frame set $P_{\rm before}(0;t)=P_{\rm after}(0;t)=1$.
For fixed totals $A,B$, the thin unframed Euler number
is $\chi_{\rm thin}=A+B-mAB$, and
\begin{equation}\label{hall:euler-alternation}
 \chi(d,d)-\chi_{\rm thin}=2\zeta(d).
\end{equation}
Thus the Vandermonde degree exactly matches the
difference of the two Euler normalizations.

\subsection{The framing scalar and regularity at one}

Let $\delta=e_\infty$, $z=X^\delta$, and let $f,g$ be
the vectors of arrow counts from and to the frame.
Thus $f\cdot d=pA(d)$ and $g\cdot d=qB(d)$.
Use the subscript $\mathrm{ext}$ for the Euler form and skew
pairing of the framed quiver.  Its Euler number is
\[
 \chi_{\rm ext}(d+\delta,d+\delta)
 =\chi(d,d)+1-(f+g)\cdot d.
\]
The common frame coordinate contributes Hilbert series
$(1-v^2)^{-1}$.  After removing the common scalar $v/(1-v^2)$,
the coefficient in either chamber is its Hilbert polynomial
multiplied by $v^{\chi(d,d)-(f+g)\cdot d}$.
Moreover
\[
 \langle\delta,d\rangle_{\rm ext}=(f-g)\cdot d,
 \qquad
 X^{d+\delta}=v^{-(f-g)\cdot d}zX^d.
\]
Moving the frame monomial to the left therefore
changes $f+g$ to $2f$.  The normalized framed series are
$zA_{\rm before}$ and $zA_{\rm after}$, where
\begin{equation}\label{hall:framed-series}
 \begin{aligned}
 A_{\rm before}(U;v)&=
 \sum_{k\ge0}\ \sum_{(A(d),B(d))=k(a,b)}
 v^{\chi(d,d)-2pA(d)}\\[-2pt]
 &\hspace{12mm}\cdot P_{\rm before}(d;v^2)\,
       \alpha^{d_A}\beta^{d_B}U^k,\\
 A_{\rm after}(U;v)&=
 \sum_{k\ge0}\ \sum_{(A(d),B(d))=k(a,b)}
 v^{\chi(d,d)-2pA(d)}\\[-2pt]
 &\hspace{12mm}\cdot P_{\rm after}(d;v^2)\,
       \alpha^{d_A}\beta^{d_B}U^k.
 \end{aligned}
\end{equation}
Each constant coefficient is one, contributed by
the pure frame.  Every coefficient is a Laurent
polynomial in $v$ with integral tag coefficients.

For an unframed dimension $d$ with $(A(d),B(d))=k\gamma$,
one has $\langle\delta,d\rangle_{\rm ext}=pA(d)-qB(d)=k$.
Hence $X^dz=v^{-2k}zX^d$, giving $Uz=v^{-2}zU$.
Cancel $v/(1-v^2)$ and $z$ in
\eqref{hall:relative-hn}.  The remaining central
monomials commute, so the result is
\begin{equation}\label{hall:framed-ratio}
 A_{\rm before}(U;v)
       =A_{\rm after}(U;v)F_{\rm H}(U;v),\qquad
 F_{\rm H}(U;v)=\frac{H(v^{-2}U;v)}{H(U;v)}.
\end{equation}
Because $A_{\rm after}$ has constant coefficient one,
its formal inverse also has Laurent-polynomial
coefficients.  Thus every coefficient of $F_{\rm H}$
is a Laurent polynomial, and we can define
\begin{equation}\label{hall:classical-limit}
 F_{\rm orig}(U)=F_{\rm H}(U;v)\big|_{v=1}.
\end{equation}
Both $H$ and $F_{\rm orig}$ are
independent of the chosen positive B\'ezout pair.

\subsection{Recovering the whole character}

For any finite-dimensional representation $E$ of $G=S_A\times S_B$, the
coefficient of an individual monomial
$\alpha^{d_A}\beta^{d_B}$ in $\ch E$ is
$\dim E^{W_d}$.  To see this directly from the
Frobenius formula, expand each power sum as a sum
of alphabet powers.  A contribution assigns one
color to each cycle.  There are $[G:W_d]$ label colorings with
multiplicity vector $d$, each with stabilizer conjugate to $W_d$.
Regrouping the average by these colorings gives
\[
 [\alpha^{d_A}\beta^{d_B}]\,\ch E
 =\frac{[G:W_d]}{|G|}\sum_{w\in W_d}\operatorname{tr}(w\mid E)
 =\dim E^{W_d}.
\]
Tensoring with the two sign
representations gives
\begin{equation}\label{hall:monomial-sign}
 [\alpha^{d_A}\beta^{d_B}]\,\iota\ch E
     =\dim\Hom_{W_d}(\sgn_{W_d},E).
\end{equation}

Permuting the colors permutes the tag variables without
changing the shuffle construction.  Adjoining a color
and then setting its tag to zero retains exactly the
dimensions having zero component at that color, and
recovers the original construction.  Thus the coefficient
of $U^k$ in $F_{\rm orig}$ is a compatible symmetric
polynomial of bidegree $(ka,kb)$.  It determines a
unique element of the ring of symmetric functions in
two alphabets: alphabets of sizes at least $ka,kb$
already distinguish every monomial symmetric function
of this bidegree.  We apply $\iota$ in this stable
ring, before specializing to any finite alphabet.

Define the two ordinary character series
\[
 \mathcal B^{p,q}(U)=\sum_{k\ge0}\ch\cB_k^{p,q}U^k,
 \qquad
 \mathcal C^{p,q}(U)=\sum_{k\ge0}\ch\cC_k^{p,q}U^k.
\]
At $v=1$, the grading powers in
\eqref{hall:framed-series} disappear.
Equations~\eqref{hall:hilbert-alternation}--\eqref{hall:monomial-sign}
and Corollary~\ref{geo:chambers} identify its before
and after coefficients with
$\iota\mathcal B^{p,q}$ and $\iota\mathcal C^{p,q}$.
Consequently \eqref{hall:framed-ratio} becomes
\begin{equation}\label{hall:character-ratio}
 \iota\mathcal B^{p,q}
      =(\iota\mathcal C^{p,q})F_{\rm orig},
 \qquad
 \mathcal B^{p,q}=\mathcal C^{p,q}F_{\rm Y},
 \quad F_{\rm Y}=\iota F_{\rm orig}.
\end{equation}
The equality holds in the completed ring of
symmetric functions in both alphabets, because
\eqref{hall:monomial-sign} identifies every monomial
coefficient in each of the sufficiently large
alphabets just described.

\begin{proposition}\label{hall:coefficient-object}
For every $k\ge0$ and every positive B\'ezout pair
$pa-qb=1$,
\begin{equation}\label{hall:attached-wall-identity}
 \ch\cD_k^{p,q}=[U^k]F_{\rm Y},\qquad
 [U^k]F_{\rm orig}=\iota\ch\cD_k^{p,q}.
\end{equation}
In particular the attached character is independent
of $(p,q)$ and
\begin{equation}\label{hall:elementary-coefficients}
 [U^k]F_{\rm orig}
   =\sum_{\lambda\vdash ka,\,\mu\vdash kb}
       n_{\lambda\mu}\,
       e_\lambda(\alpha)e_\mu(\beta),
 \qquad n_{\lambda\mu}\in\N.
\end{equation}
\end{proposition}

\begin{proof}
Induct on $k$, with the assertion quantified over
all positive pairs $(p,q)$ at each stage.
The case $k=0$ is the one-dimensional empty
particle algebra.  Frobenius characteristic
sends induction of external tensor products to
multiplication, so Theorem~\ref{geo:decomposition}
gives
\[
 \ch\cB_k^{p,q}
  =\sum_{r+l=k}
       (\ch\cC_r^{p,q})
       (\ch\cD_l^{p+mrb,q+mra}).
\]
Whenever $r>0$, we have $l<k$ and
$(p+mrb)a-(q+mra)b=1$.  The induction hypothesis
therefore replaces that attached character by
$[U^l]F_{\rm Y}$.  Comparing with the coefficient
of $U^k$ in \eqref{hall:character-ratio} leaves
only $r=0$ and proves
\eqref{hall:attached-wall-identity}.  Finally apply
$\iota$ to \eqref{hall:attached-young} to obtain
\eqref{hall:elementary-coefficients}.
\end{proof}

\subsection{Identification with formal two-input reordering}

On the aggregate lattice,
for $w=(R,S)$ set $K_w=m(aS-bR)$.  By
\eqref{hall:bipartite-euler},
$\langle\gamma,w\rangle=-K_w$.  Conjugation by the
central factor is exactly
\begin{equation}\label{hall:conjugation}
 X^w\longmapsto
 X^w\frac{H(v^{-2K_w}U;v)}{H(U;v)}.
\end{equation}
For $K>0$, the ratio telescopes as
\[
 \frac{H(v^{-2K}U;v)}{H(U;v)}
     =\prod_{j=0}^{K-1}F_{\rm H}(v^{-2j}U;v).
\]
For negative $K$ it is the inverse of the
corresponding finite product, and for $K=0$
it is one.  Coefficientwise regularity already
proved in \eqref{hall:framed-ratio} permits
specialization at $v=1$.  Substituting
$U=x^ay^b$ gives the classical operation
\begin{equation}\label{hall:actual-wall-action}
 x^Ry^S\longmapsto
 x^Ry^S F_{\rm orig}(x^ay^b)^{m(aS-bR)}.
\end{equation}

An arrowless single-color axis has series
\[
 E_v(z)=\sum_{n\ge0}
   \frac{v^{n^2}z^n}{\prod_{j=1}^n(1-v^{2j})}.
\]
Direct comparison of coefficients gives
$E_v(v^{-2}z)=(1+v^{-1}z)E_v(z)$.
The two aggregate axis factors are
\[
 \prod_{i=1}^sE_v\bigl(\alpha_iX^{(1,0)}\bigr),\qquad
 \prod_{j=1}^tE_v\bigl(\beta_jX^{(0,1)}\bigr).
\]
The same conjugation calculation gives their classical actions
\begin{equation}\label{hall:axis-actions}
 (x,y)\longmapsto(x,yP(x)^m),\qquad
 (x,y)\longmapsto(xQ(y)^{-m},y),
\end{equation}
where $P(z)=\prod_i(1+\alpha_i z)$ and
$Q(z)=\prod_j(1+\beta_j z)$.

The full polynomial series is the $A$-axis
factor followed by the $B$-axis factor.  This
can be checked in the shuffle algebra: a
split into all $A$-particles first and all
$B$-particles second has kernel one, so its
product is the full polynomial space.
For a slope increasing from the $A$-axis
to the $B$-axis, Theorem~\ref{hall:hn}
refactors the same full series into the
$B$-axis, the ordered interior central
factors, and the $A$-axis.  Taking
conjugations and the classical limits
above gives precisely the formal
two-input reordering of
\eqref{hall:axis-actions}.  Uniqueness can
also be seen directly degree by degree:
at the first unresolved degree an
interior monomial belongs to exactly one
ray, and its correction appears linearly.

\begin{theorem}[Two-input positivity]\label{hall:two-input}
Let
\[
 P(z)=1+c_1z+\cdots+c_rz^r,\qquad
 Q(z)=1+d_1z+\cdots+d_sz^s
\]
have independent coefficients.  In the
formal reordering of
$(x,y)\mapsto(x,yP(x))$ and
$(x,y)\mapsto(xQ(y)^{-1},y)$,
write the factor on each primitive
interior ray $(a,b)$ in the form
\[
 x^Ry^S\longmapsto x^Ry^S
 f_{a,b}(x^ay^b)^{aS-bR},\qquad f_{a,b}(0)=1.
\]
Every coefficient of $f_{a,b}$ belongs to
$\N[c_1,\ldots,c_r,d_1,\ldots,d_s]$.
This includes every multiple of the
primitive ray.
\end{theorem}

\begin{proof}
Set $m=1$ in
\eqref{hall:actual-wall-action}.
Because $\gcd(a,b)=1$, its normal
$(R,S)\mapsto aS-bR$ is primitive.
Thus $f_{a,b}=F_{\rm orig}$ with the
indicated ray variable.  The
coefficients $c_i,d_j$ are the
elementary symmetric functions
$e_i(\alpha),e_j(\beta)$.  Formula
\eqref{hall:elementary-coefficients}
is a polynomial with nonnegative
integer coefficients in those
generators.  They are algebraically
independent for alphabets of sizes
$r,s$; elementary functions beyond
these sizes specialize to zero.
The resulting equality therefore
proves the assertion over the
universal coefficient ring and
under every positive specialization
of its coefficients.
\end{proof}

\section{Positive formal wall operations}\label{wall:formal}

We now pass from Theorem~\ref{hall:two-input} to arbitrary rank.
We use finite quotients of a graded Lie algebra throughout.
The several-input mechanism is established in
\cite[Section~9.2]{BLM25b}; our formal transport is adapted from
\cite[Section~4]{OpenAI26}.  We give the details for the present
coefficient convention and primitive ambient normals.

\subsection{The completed Hamiltonian group}

Let \(M\) be a lattice, let \(\Omega:M\times M\to\Z\) be an alternating
form, and let \(C=\{p_1,\ldots,p_n\}\) be part of a basis of \(M\).
Write
\[
 C^+=\sum_i\N p_i,\qquad
 \left|\sum_i a_i p_i\right|=\sum_i a_i .
\]
Assume that the span of \(C\) meets \(\rad\Omega\) only at zero.
Let \(R_+\) be a subsemiring of a characteristic-zero domain \(R\),
and put \(K=\operatorname{Frac}(R)\).
The completed Lie algebra
\begin{equation}\label{wall:lie}
 \mathfrak g_C=\prod_{a\in C^+\setminus\{0\}}KX^a,
 \qquad [X^a,X^b]=\Omega(a,b)X^{a+b}
\end{equation}
is filtered by root degree.  Its quotient in degrees at most \(d\) is
nilpotent and finite-dimensional over \(K\).  We denote the corresponding
Baker--Campbell--Hausdorff group by \(G_C\), understood as the inverse
limit of these nilpotent groups.
It acts on monomials by Hamiltonian derivations,
\[
 \{X^a,X^w\}=\Omega(a,w)X^{a+w}.
\]
The action is faithful: a nonzero coefficient at the first root \(a\)
of a Hamiltonian is detected on some \(X^w\), since
\(\Omega(a,-)\ne0\).  All exponential actions are well-defined on
series whose supports are contained in a finite union of translates of
\(C^+\).

If \(a\) is primitive on a positive root ray, write
\(\Omega(a,-)=\delta_a n_a\), where \(\delta_a>0\) and
\(n_a\in M^*\) is primitive.  The ray Hamiltonian
\(H=\sum_{j\ge1}h_jX^{ja}\) acts by
\begin{equation}\label{wall:ray-function}
 \exp(\{H,-\})(X^w)=X^w f(X^a)^{n_a(w)},
 \qquad
 f(Z)=\exp\left(\delta_a\sum_{j\ge1}jh_jZ^j\right).
\end{equation}
We call \(f\) the wall function with primitive normal.
Indeed, \(\{H,X^w\}/X^w\) is
\(n_a(w)\delta_a\sum_jjh_jX^{ja}\), and the derivation annihilates
every \(X^{ja}\).  Exponentiating proves the formula.
Positivity will concern the coefficients of the wall function \(f\).

\begin{lemma}[Three-factor decomposition]\label{wall:three-factor}
For \(h\in M_\R^*\), every \(g\in G_C\) has a unique factorization
\[
 g=g_+(h)g_0(h)g_-(h),
\]
where the logarithms of the three factors are supported on roots
with positive, zero, and negative \(h\)-value, respectively.
These factorizations are compatible with truncation and with
refinement under a sufficiently small displacement of \(h\).
\end{lemma}

\begin{proof}
The three indicated spaces are Lie subalgebras, since signs are preserved
by addition within each one.  Work first through degree \(d\).
Suppose that the factors have been found below degree \(s\).
For a root \(a\) of degree \(s\), its unknown logarithmic coefficient
occurs with coefficient one in exactly one of the three factors.
Every other contribution to the coefficient of \(X^a\) is a
commutator involving roots of smaller degree.  Thus the coefficient
is determined uniquely.  This proves existence, uniqueness, and
compatibility for increasing \(d\).

For the refinement assertion, take \(h'\) close enough to \(h\) that
the signs of all nonzero \(h\)-values through degree \(d\) are unchanged.
Factor \(g_0(h)\) according to the signs of \(h'\).  Its positive
factor can be multiplied into \(g_+(h)\), and its negative factor
into \(g_-(h)\); the three resulting factors have precisely the
required signs.  Uniqueness identifies them with the factors for
\(h'\).  Passing through the compatible finite quotients proves the
assertion.
\end{proof}

In a finite quotient, the finitely many hyperplanes \(a^\perp\)
divide \(M_\R^*\) into cells.  At a generic point of a codimension-one
cell, all roots with zero value lie on one ray, so \(g_0(h)\)
has a wall function.  A crossing from its positive side to its
negative side acts by this middle factor; the reverse crossing
acts by its inverse.  Lemma~\ref{wall:three-factor} shows that the
action from the all-positive chamber to a generic \(h\) is \(g_-(h)\).
Consequently path products depend only on their endpoints.  This is
the consistency property used below.

Conversely, a consistent central system of such wall factors is
recovered from its total product \(g\) from the all-positive chamber
to the all-negative chamber.  Indeed, choose a covector \(\eta\)
positive on \(C\), and use the path \(h+t\eta\), with \(t\)
decreasing from a large positive value to a large negative value.
The roots crossed before, at, and after \(t=0\) have negative,
zero, and positive \(h\)-value.  Grouping these factors gives the
three-factor decomposition of \(g\).  The total product is
independent of \(h\) by consistency, and uniqueness recovers each
middle factor.  This argument is made in every finite quotient.
Thus uniqueness of \(g\) below is also uniqueness of the wall
system, up to subdividing its cells.

Put \(V(a)=\Omega(-,a)\in M_\R^*\).  The point \(V(a)\) lies in
\(a^\perp\).  It specifies the incoming direction of a wall on
the ray of \(a\).  The following observation deals with the fact that
this point need not be generic.

\begin{lemma}[Incoming prescription]\label{wall:incoming-prescription}
For each \(i\), choose a polynomial \(Q_i(Z)\) with constant term one,
and write
\[
 \Omega(p_i,-)=\delta_i n_i,\qquad
 \log Q_i(Z)=\sum_{j\ge1}c_{ij}Z^j,
\]
where \(n_i\) is primitive and \(\delta_i>0\).
There is a unique \(g\in G_C\) for which
\begin{equation}\label{wall:incoming-H}
 [X^a]\log g_0(V(a))=
 \begin{cases}
  c_{ij}/(\delta_i j),&a=jp_i,\ j\ge1,\\
  0,&a\text{ lies on no simple ray}.
 \end{cases}
\end{equation}
At a small generic displacement within \(a^\perp\) of the incoming
direction \(V(a)\), these are the incoming coefficients.
\end{lemma}

\begin{proof}
The coefficient of \(X^a\) in \(\log g\) enters the left side of
\eqref{wall:incoming-H} with coefficient one.  All remaining terms
involve smaller roots, by the proof of
Lemma~\ref{wall:three-factor}.  Thus \eqref{wall:incoming-H}
determines \(\log g\) recursively.

Let \(\lambda_a(H)=[X^a]H\).  On the Lie subalgebra supported in
\(\ker V(a)\), this functional annihilates every bracket.
In fact, if \(b+c=a\) and \(\Omega(b,a)=0\), then
\(\Omega(b,c)=\Omega(b,a-b)=0\).  The same argument applied to the
last bracket in a nested bracket shows that
\[
 \lambda_a(\operatorname{BCH}(H_1,H_2))
 =\lambda_a(H_1)+\lambda_a(H_2)
\]
for \(H_1,H_2\) in this subalgebra.
Refine \(g_0(V(a))\) at a small generic displacement in \(a^\perp\).
The factors of strict sign cannot contain \(X^a\), and the displayed
additivity proves that its coefficient in the middle factor is
unchanged.  The same argument applies to every positive multiple of
\(a\).  Hence the incoming simple wall has function \(Q_i\) by
\eqref{wall:ray-function}, and all nonsimple incoming functions are one.
\end{proof}

\subsection{Two inputs on an ambient lattice}

We apply the two-input theorem while retaining the integral normals
of \(M\).

\begin{lemma}\label{wall:ambient-two-input}
Suppose that
\[
 \phi_i(X^w)=X^wP_i(X^{r_i})^{n_i(w)}
 \qquad(i=1,2),
\]
where \(n_i\in M^*\), \(n_i(r_i)=0\), the \(n_i\) are positive
scalar multiples of \(\Omega(r_i,-)\), and the polynomials \(P_i\)
have constant term one.  If their coefficients belong to \(R_+\),
then all functions in their ordered two-input factorization, when
written with primitive integral normals on \(M\), have coefficients
in \(R_+\).
\end{lemma}

\begin{proof}
The commuting case is immediate.  Otherwise, after relabeling, put
\[
 u=n_1(r_2)>0,\qquad v=-n_2(r_1)>0,\qquad
 e_1=r_1/v,\quad e_2=r_2/u.
\]
In the enlarged lattice
\(M'=M+\Z e_1+\Z e_2\), both \(n_1\) and \(n_2\) remain integral:
their values on \(e_1,e_2\) are \((0,1)\) and \((-1,0)\).
On \(L=\Z e_1+\Z e_2\), the two operations are the standard
two-input operations for
\[
 P_1(x^v),\qquad P_2(y^u).
\]
Theorem~\ref{hall:two-input}, with absent coefficients specialized
to zero, therefore gives positive output functions. On a primitive
\(L\)-ray \(r=ae_1+be_2\), its ambient normal is \(an_1+bn_2\).
Indeed, write \(n_i=\lambda_i\Omega(r_i,-)\) with \(\lambda_i>0\).
Then
\[
 \lambda_1v=\lambda_2u,\qquad
 an_1+bn_2=(\lambda_1v)\Omega(ae_1+be_2,-),
\]
which gives the required direction and orientation.

The factorization is also valid on all ambient monomials.  To see
this, write \(\partial_n(X^w)=n(w)X^w\); then
\[
 [X^r\partial_n,X^s\partial_m]
 =X^{r+s}\bigl(n(s)\partial_m-m(r)\partial_n\bigr).
\]
Every covector generated here lies in the span of \(n_1,n_2\),
whose restriction to \(L\) is injective.  Thus an identity detected
on \(L\) is an identity of these derivations on \(M'\), and hence
of their exponential actions.

The logarithms of the inputs have support in
\(\N r_1+\N r_2\).  Brackets, exponentials, and the recursive
ordered factorization preserve this support monoid.
Equation~\eqref{wall:ray-function} shows that the output functions
preserve it as well.  Their nonconstant monomials therefore belong
to \(M\). If \(\rho r\in M\), the values
\(n_1(\rho r)=\rho b\) and \(n_2(\rho r)=-\rho a\) are integers.
Coprimality of \(a,b\) gives \(\rho\in\Z\), so
\[
 M\cap\Q r=\Z(hr)\qquad\text{for some }h\in\Z_{>0}.
\]
The support condition therefore writes the output function as
\(f(Z)=g(Z^h)\), where \(Z=X^r\) and \(g\) has the same nonzero
coefficients as \(f\). If \(an_1+bn_2=t n_{\rm prim}\) on \(M\),
then \(t\in\Z_{>0}\), and the action on an ambient monomial is
\[
 X^w\longmapsto X^w
       \bigl(g(X^{hr})^t\bigr)^{n_{\rm prim}(w)}.
\]
Thus the function in the primitive ambient ray variable, with
primitive integral normal, is \(g^t\). It has coefficients in \(R_+\).
\end{proof}

\subsection{Several inputs and higher rank}

\begin{proposition}\label{wall:many-input}
Let a finite collection of incoming polynomial line functions have
roots in a common pointed rank-two cone. The lines pass through the
origin, and the functions use the primitive integral normals of the
ambient lattice. If their constant terms are one and their
coefficients belong to \(R_+\), then they have a consistent
completion whose additional outgoing ray functions have coefficients
in \(R_+\). The assertion holds coefficientwise for every positive
integer weight filtration with finite pieces.
\end{proposition}

\begin{proof}
We retain the ambient normals, so every two-input operation below
is covered by Lemma~\ref{wall:ambient-two-input}. Commuting inputs
already form a consistent diagram. Otherwise work in the dual of
the two-dimensional root span, whose alternating pairing is
nondegenerate.

Give each nonconstant original input monomial an independent
coefficient \(c_s\) and a label \(z_s\). The label monoid is
\(F=\N^S\), with positive integer weights \(w_s\), and the geometric
exponents define a map \(\rho:F\to L\) to the root lattice.
A labeled monomial \(z^\alpha X^{\rho(\alpha)}\) has weight
\(\sum_s w_s\alpha_s\). Different labels may have the same geometric
image. All operations preserve this grading, whose bounded pieces
are finite. Pointedness gives \(\rho(\alpha)\ne0\) for
\(\alpha\ne0\).

For full-line inputs at one point, the additional outgoing
correction functions are determined recursively. At the first
unresolved weight, the logarithm of the small-circle product is a
finite sum of labeled Hamiltonian monomials. Each monomial has one
prescribed outgoing ray. Its correction coefficient enters the
circle product linearly with a nonzero primitive-normal conversion
factor, so a unique choice cancels that defect. These corrections
are central modulo the next weight. This proves existence,
uniqueness, and rational-polynomial dependence on the input
coefficients. To count input occurrences, multiply all \(c_s\) by
\(\epsilon\). Modulo \(\epsilon^2\), all operations commute and the
opposite crossings of each full line cancel. Every nonconstant
additional correction therefore contains at least two input
occurrences. The original full lines remain unchanged: if an input
line has function \(P\) and its combined outgoing function is \(F_0\),
this construction determines the additional factor \(F_0/P\).

Uniformly over all finite labeled data and positive integer weights,
we prove the following assertions simultaneously through weight \(d\):
\begin{enumerate}
\item the additional central correction functions have nonnegative
integral polynomial coefficients in the independent \(c_s\);
\item after any fixed rational translation of the original lines
with distinct parallel lines and no triple original intersection,
there is a finite diagram, consistent through weight \(d\), consisting
of those unchanged full lines and additional outgoing rays with
such coefficients. Each additional ray starts in weight at least two.
\end{enumerate}
Combine rays with the same base point and direction, and read
overlapping collinear germs by multiplying their functions. The
joints are the ray bases and intersections of nonparallel supports.
Both assertions in weight one follow from the first-order
calculation above.

Assume both assertions through weight \(d\), and take a translated
diagram furnished by the second assertion. At a joint \(q\), use as
local full-line inputs the original lines through \(q\) and the
correction rays whose relative interiors contain \(q\). Rays based
at \(q\) supply the outgoing germs. Consistency through weight \(d\)
and local uniqueness identify their functions through that weight
with the additional completion of the through-going inputs.
Consequently local recomputation preserves every assigned lower
coefficient.

An additional coefficient of weight \(d+1\) uses at least two
positive-weight input occurrences, so only input monomials of
weight at most \(d\) can contribute. Decompose these retained
functions into homogeneous labeled monomials and give each monomial
a fresh local label of its original total weight. Its scalar
coefficient is a nonnegative polynomial in the \(c_s\), by the affine
induction hypothesis. In particular, the calculation depends only
on the already assigned coefficients of every through-going ray.

Consider a local label multidegree \(\alpha\) of weight \(d+1\).
If it uses a label of weight at least two, then
\[
 \sum_s\alpha_s
 =d+1-\sum_s(w_s-1)\alpha_s\le d.
\]
Give all local labels weight one, retaining their geometric exponents
and normals. The central induction assertion through weight \(d\)
makes this same coefficient a nonnegative integral polynomial in the
local input coefficients. Substituting their positive expressions
preserves positivity.

If every used label has weight one, it comes from an original line,
since every generated ray starts in weight at least two. At most
two original lines pass through \(q\). Set all other local labels to
zero; label homogeneity preserves the specified coefficient.
Lemma~\ref{wall:ambient-two-input} gives its positivity. This argument
also covers different weights for different monomials of one
original polynomial.

At each old joint, assign these weight \(d+1\) coefficients to its
outgoing corrections, combining equal directions at that base.
There are finitely many joints and finitely many monomials at this
weight, so only finitely many rays are added. Each modification has
weight \(d+1\) and is central modulo weight \(d+2\). At an old joint,
modifications from other bases are through-going central factors
whose opposite crossings cancel. At every new intersection away
from the bases the same cancellation applies. Thus every joint loop
is trivial through weight \(d+1\). In a homotopy of a generic path,
crossing a smooth part of a wall inserts an operation and its inverse;
joint loops are the remaining changes. Every closed path in the
finite planar arrangement therefore has product one. This proves
the affine assertion through weight \(d+1\).

To obtain the central assertion, dilate this finite affine diagram
by a positive scalar tending to zero. A fixed circle enclosing all
joints has product one. Every original line tends to its prescribed
central line, and each correction ray tends to the outgoing half-ray
in direction \(-V(\rho(\alpha))\). The limiting crossing order changes
only among factors of the same geometric direction, which commute.
Translation and positive dilation preserve roots and primitive
ambient normals. Coincident outgoing corrections consequently use
the same primitive normal, and their functions multiply. These
products have nonnegative integral coefficients. The unchanged
original lines remain separate, including in directions that receive
additional corrections. The limiting central diagram is consistent;
local uniqueness identifies its corrections with the required ones.

This completes the simultaneous induction. Central uniqueness makes
the truncations compatible. Finally specialize \(c_s\) to the given
coefficients and put \(z_s=1\). Pointedness makes this specialization
finite at each geometric exponent, proving the proposition.
\end{proof}

\begin{theorem}\label{wall:positive-functions}
For the incoming prescription of
Lemma~\ref{wall:incoming-prescription}, assume that the coefficients
of every \(Q_i\) lie in \(R_+\).
Every primitive-normal wall function of the resulting consistent
system has coefficients in \(R_+\).
\end{theorem}

\begin{proof}
We argue in finite root degree.  Fix a positive ray \(a\), a
generic cell of \(a^\perp\), and a degree bound \(d\).
Within \(a^\perp\), follow a generically displaced line parallel
to \(V(a)\), from the incoming direction to that cell.
Only finitely many hyperplanes occur through degree \(d\).
A hyperplane \(b^\perp\) with \(\Omega(b,a)=0\) is parallel to
the line and may be avoided.  A generic displacement avoids
intersections with three linearly independent normals.  Every
joint where the factor on \(a^\perp\) changes therefore has a
two-dimensional root span and a nonzero alternating pairing.
By refinement in Lemma~\ref{wall:three-factor}, the change is an
ordered rank-two factorization.

Induct on \(d\), and then along the finitely many joints of this
line. At each joint take the germ on the \(+V(b)\)-side as the
incoming germ for an incident root ray \(b\). For the followed ray
\(a\), this is the preceding segment, whose function is known
through degree \(d\). The other incoming germs are known through
degree \(d-1\). An unknown degree \(d\) term on another ray enters
that degree only linearly and on the same ray; every interaction
has larger degree. Set their remaining coefficients to zero and
apply Proposition~\ref{wall:many-input}, retaining the primitive
normals of \(M\). The outgoing function on the followed ray is its
incoming function multiplied by the additional positive correction.
Local uniqueness identifies this product through degree \(d\) with
the outgoing function, independently of the zero extensions.
It is positive. The initial incoming function is \(Q_i\) on a simple
ray and one otherwise. Compatibility of truncations completes the
induction.
\end{proof}

\subsection{A coefficient recursion}

A transported expression means one fixed finite Laurent polynomial
in one chamber, with its values in other chambers obtained by the
consistent path operations.  These values may be infinite series,
but their supports remain in the same finite union
\(\mathcal S=\bigcup_{\nu=1}^t(m_\nu+C^+)\).
For \(w\in M\), define its incoming coefficient by
\begin{equation}\label{wall:incoming-coefficient}
 A_w(F)=[X^w]F(V(w)+\varepsilon),
\end{equation}
where a sufficiently small generic displacement is taken at the
finite order needed to compute this coefficient.
This number does not depend on the displacement.  Indeed, a wall
separating two such choices has root \(a\) with
\(\Omega(a,w)=0\).  Its possible source monomials \(w-ja\)
have the same zero pairing with \(a\), and hence cannot change
the coefficient of \(X^w\).

\begin{proposition}\label{wall:positive-recurrence}
Assume that the coefficients of the \(Q_i\) belong to \(R_+\).
If all incoming coefficients of a transported expression also
belong to \(R_+\), then every coefficient of every one of its
values belongs to \(R_+\).
\end{proposition}

\begin{proof}
For a generic target \(h\), follow \(h+sV(w)\) from large \(s\)
down to zero. All walls are conical, so positive rescaling identifies
the initial chamber with that of \(V(w)+s^{-1}h\). Its
\(X^w\)-coefficient is therefore \(A_w(F)\).
At a crossing with primitive root \(a\), the sign
of the crossing is the sign of
\(\Omega(a,w)\).  The source monomial \(w-ja\) has exactly the
same pairing.  By \eqref{wall:ray-function}, the operation on
that source consequently involves a nonnegative integral power
of the positive wall function of Theorem~\ref{wall:positive-functions}.
Write \(J_i(w-ja_i,j)\in R_+\) for its coefficient adding
\(ja_i\), with \(j>0\), at the \(i\)-th crossing.
Explicitly, if the wall function and its primitive normal are
\(f_i\) and \(n_i\), then
\[
 J_i(w-ja_i,j)=[T^j]f_i(T)^{|n_i(w)|}.
\]
The coefficient adding zero is one.
Taking successive differences gives
\begin{equation}\label{wall:telescope}
 [X^w]F(h)=A_w(F)+
 \sum_i\sum_{j>0}
 J_i(w-ja_i,j)[X^{w-ja_i}]F(h_i),
\end{equation}
where \(h_i\) is the chamber immediately before that crossing
in this oriented path.

Every source on the right is strictly smaller than \(w\) in
the addition order of \(C^+\).
The interval
\(\{u\in\mathcal S:w-u\in C^+\}\) is finite, because \(C\)
is part of a lattice basis.  It also bounds the roots and
crossings needed in \eqref{wall:telescope}.  Induct on this
finite partially ordered set, simultaneously for all target
chambers.  For a minimal element the formula is its incoming
coefficient; each subsequent element is a sum of products in
\(R_+\).  Terms outside \(\mathcal S\) vanish.
This proves the proposition and the finiteness of the recursive
calculation for each specified coefficient.
\end{proof}

\section{Mutation and finite Laurent fibers}\label{wall:mutation}

\subsection{The lattice attached to a generalized seed}

Let \(\widetilde B\) have \(N\) rows and \(n\) mutable columns,
and let \(D=\diag(\delta_1,\ldots,\delta_n)\) symmetrize its
principal part \(B\).  Add \(n\) auxiliary frozen rows \(I_n\);
write the resulting matrix as \(\widehat B\), and its auxiliary
variables as \(Y_1,\ldots,Y_n\).
On \(M=\Z^N\oplus\Z^n\), let \(\pi:\Z^N\to\Z^n\) select
the mutable coordinates and set
\begin{equation}\label{wall:seed-lattice}
 p_i=-\widehat b_i,\qquad n_i(w)=-w_i,\qquad
 \Omega=
 \begin{pmatrix}
  0&-\pi^tD\\
  D\pi&-DB
 \end{pmatrix}.
\end{equation}
The matrix is alternating, and direct multiplication gives
\begin{equation}\label{wall:compatibility}
 \Omega(p_i,w)=\delta_i n_i(w),\qquad
 n_i(p_j)=b_{ij},\qquad
 \Omega\left(\sum_i a_ip_i,e_j\right)=-\delta_j a_j
 \quad(1\le j\le n).
\end{equation}
The auxiliary coordinates of the \(p_i\) form \(-I_n\);
thus they extend to a lattice basis.  The last identity in
\eqref{wall:compatibility} proves the required faithfulness on
the root span, with arbitrary frozen rows.

For the exchange polynomial \(P_i(Z)=\sum_{s=0}^{r_i}q_{i,s}Z^s\),
put \(Q_i=P_i/q_{i,0}\).
The simple incoming operation is
\[
 \phi_i(X^w)=X^wQ_i(X^{p_i})^{n_i(w)}.
\]
The preceding section constructs the corresponding consistent
system.  We next compare it with the system of a mutated seed.
The support estimate below uses the degree of \(Q_i\).

\subsection{Finiteness in one mutation direction}

Fix \(p\in C\), write \(\Omega(p,-)=\delta n\) with
\(\delta>0\), and let its incoming polynomial \(Q\) have degree
\(r\), constant term one, and nonzero leading coefficient.
For \(u=\sum_{c\in C\setminus\{p\}}u_c c\ne0\), with \(u_c\in\N\), define
\[
 |u|_{\ne p}=\sum_{c\ne p}u_c,\qquad
 M_\sigma(u)=r\sum_{c\ne p}[-\sigma n(c)]_+u_c
 \quad(\sigma\in\{+1,-1\}).
\]

\begin{lemma}[Finite fibers]\label{wall:fiber}
On the open half-space \(\sgn h(p)=\sigma\), every nonpure
wall Hamiltonian exponent \(kp+u\) satisfies
\begin{equation}\label{wall:fiber-bound}
 0\le k\le M_\sigma(u).
\end{equation}
Every nonpure wall operation and its inverse consequently has
finite Laurent support in the \(p\)-direction at each fixed
non-\(p\) degree when applied to a monomial.
\end{lemma}

\begin{proof}
The pure wall has function \(Q\) on every generic part of
\(p^\perp\). A sum of positive roots lies on \(\N p\) precisely
when every summand does, and Hamiltonians on this ray commute.
Thus its coefficients remain those of the incoming pure wall.

We induct on \(|u|_{\ne p}\), verifying a particular \(k\)
first in an arbitrary sufficiently large full-root truncation.
If \(n(u)\ne0\), call
\(\sigma=\sgn n(u)\) the upstream side.
For a point of the wall \((kp+u)^\perp\) on that side,
the line towards its incoming end has \(p\)-value
\[
 h(p)+s\Omega(p,kp+u)=h(p)+s\delta n(u)
 \quad(s\ge0),
\]
so it does not cross \(p^\perp\).
At the incoming end only simple rays can have nonzero data;
for a nonpure one, \(k=0\).

At any joint off \(p^\perp\), all active roots have positive
non-\(p\) degree.  A nonlinear term of the current
non-\(p\) degree is made from strictly smaller positive
non-\(p\) degrees, while a term of the current degree enters
only linearly on its own ray.  The set specified by
\eqref{wall:fiber-bound} is closed under addition on a fixed
side.  Therefore the coefficient recursion for the local
factorization preserves it.  Following the finitely many joints
proves the upstream bound for the specified \(k\), and hence
uniformly for all \(k\).

At a generic joint on \(p^\perp\), the non-\(p\) projections
of the other roots are positive multiples of a common direction.
Their nonzero \(n\)-values have the same sign.
Move the pure factor across their ordered product.
The needed conjugation on Hamiltonians is Poisson pullback,
and on a monomial it is
\begin{equation}\label{wall:pure-conjugation}
 X^{kp+w}\longmapsto X^{kp+w}Q(X^p)^{|n(w)|}.
\end{equation}
It increases the \(p\)-exponent by at most \(r|n(w)|\).
For these roots,
\[
 M_{-\sigma}(w)-M_\sigma(w)=r|n(w)|.
\]
The conjugated product therefore obeys the downstream bound.
Ordered refactorization cannot produce a first term outside an
additive set containing the support of the product: at such a
first term the product coefficient is zero, and every contribution
already determined from smaller roots also has permitted support.
This proves the downstream bound.  Subsequent off-cut joints
are handled by the same induction as before.
If \(n(u)=0\), the incoming line is parallel to the pure cut,
the two numerical bounds coincide, and the argument works
separately on each side.

Finally, an exponential or inverse at positive non-\(p\)
degree uses only finitely many decompositions at a fixed such
degree.  Applying the just proved bound to each factor gives
finite \(p\)-support.  The pure Hamiltonian may have infinitely
many \(p\)-terms; its action is the explicitly rational map
given by the polynomial \(Q\).
\end{proof}

\subsection{Reversal of an exchange polynomial}

Write
\[
 P(Z)=A+\sum_{j=1}^{r-1}q_jZ^j+BZ^r,\qquad
 Q=P/A,\qquad \tau=B/A,
\]
and define
\begin{equation}\label{wall:reversal}
 Q^\vee(Z)=\tau^{-1}Z^rQ(Z^{-1}),\qquad
 S(w)=w-rn(w)p,\qquad
 S_\tau(X^w)=\tau^{-n(w)}X^{S(w)}.
\end{equation}
Since \(n(p)=0\), \(S\) is an integral unimodular shear.
It preserves \(\Omega\): the two cross terms in
\(\Omega(Su,Sv)\) cancel because
\(\Omega(p,w)=\delta n(w)\).
The scalar in \(S_\tau\) is a multiplicative character, so
\(S_\tau\) is a Poisson automorphism of the rational torus.
If \(\phi_{p,Q}(X^w)=X^wQ(X^p)^{n(w)}\), then
\begin{equation}\label{wall:reversal-identity}
 S_\tau\phi_{p,Q}=\phi_{-p,Q^\vee}^{-1}.
\end{equation}
Indeed, the primitive normal of \(-p\) is \(-n\), and both
sides send \(X^w\) to
\[
 X^w\bigl(\tau^{-1}X^{-rp}Q(X^p)\bigr)^{n(w)}.
\]
This is a rational identity for every integer \(n(w)\).

Replace the simple-root set by
\begin{equation}\label{wall:new-cone}
 C'=\{-p\}\cup
 \{c'=c+r[-n(c)]_+p:c\in C\setminus\{p\}\}.
\end{equation}
It is again part of a lattice basis.
Let \(L_+=\id\) and \(L_-=S\).  For a root satisfying
\eqref{wall:fiber-bound}, direct calculation gives
\begin{equation}\label{wall:cone-transform}
 L_\sigma(kp+u)
 =\sum_{c\ne p}u_cc'
   +(M_\sigma(u)-k)(-p)\in(C')^+.
\end{equation}
Put \(b_0=r\max_{c\ne p}|n(c)|\), with \(b_0=0\) if there is
no other root.  A pushed root of degree at most \(d\) requires
an old root of degree at most \((b_0+1)d\), because
\(k\le b_0|u|_{\ne p}\) and its new degree is at least
\(|u|_{\ne p}\).  Thus these changes of cone make sense in
compatible finite truncations.

\begin{lemma}[The mutated formal system]\label{wall:mutated-system}
Use the identity on the half-space \(h(p)>0\) and \(S_\tau\)
on \(h(p)<0\), with the corresponding dual linear change of
the base point.  Replace the pure factor by
\((-p,Q^\vee)\).  The result is the consistent system for
the cone \(C'\) with incoming functions
\begin{equation}\label{wall:new-incoming}
 Q^\vee\text{ on }-p,\qquad
 \begin{cases}
 Q_c(X^{c'}),&n(c)\ge0,\\
 Q_c(\tau^{-n(c)}X^{c'}),&n(c)\le0
 \end{cases}
 \text{ on }c'.
\end{equation}
All other incoming coefficients vanish.
\end{lemma}

\begin{proof}
Choose a lattice complement to \(p\) containing the other
simple roots, and put \(Z=X^p\).
Work over \(K(Z)\), completing only in the positive monoid
generated by the other roots modulo \(p\); allow finite unions
of support translates for transported expressions.
At a fixed projected exponent the coefficient is a rational
function of \(Z\).  Lemma~\ref{wall:fiber} makes all
nonpure operations and their inverses well-defined in this
ring.  The pure operation is rational in \(Z\), and \(S_\tau\)
fixes \(Z\) and the projected exponents.

Old consistency holds in this common ring.  To verify it,
expand \(K(Z)\) injectively into \(K((Z))\).
At a fixed non-\(p\) degree the nonpure roots are finite by
\eqref{wall:fiber-bound}; a further prescribed coefficient of
\(Z\) is tested in a finite full-root truncation.  Old
consistency holds there.  Hence a rational difference of two
path products has zero Laurent expansion coefficientwise
and is zero.
Equation~\eqref{wall:reversal-identity} now gives consistency
of the pushed system in the common rational ring.
Expanding at \(Z^{-1}=0\), with
\eqref{wall:cone-transform}, places it in the \(C'\)-completion.

It remains to check the incoming data, including their
vanishing away from simple roots.  Symplecticity gives
\[
 V(Sw)=V(w)\circ S^{-1},\qquad n(Sw)=n(w).
\]
An incoming direction for \(c\) therefore lies on the
identity piece if \(n(c)>0\), and on the \(S_\tau\) piece
if \(n(c)<0\).  This produces exactly the two functions
on \(c'\) in \eqref{wall:new-incoming}.  The pure incoming
function is \(Q^\vee\) by
\eqref{wall:reversal-identity}.  An effective root \(a'\)
not on a new simple ray has no incoming coefficient.  To check this
explicitly, suppose first that \(n(a')>0\).  Its incoming
direction lies on the identity piece, so its inverse image
is \(a'\).  An old simple root on this piece has
\(n(c)>0\), and is precisely the new simple root \(c'=c\).
Thus \(a'\) has an inverse image on no old simple ray,
or has no inverse image in the old positive support.  The
coefficient vanishes in either case.  If \(n(a')<0\), use
the inverse image \(S^{-1}a'\).  The sign of its \(n\)-value
is unchanged.  The old simple roots on this piece map
exactly to the new simple roots \(c'=S(c)\), so the same
argument applies.  This also checks every positive multiple
of the root.

Directions with \(n(a')=0\) lie along the cut.
Both pieces fix their exponents and their coefficient
characters.  At the possibly nongeneric incoming point,
the coefficient functional for \(a'\) annihilates brackets
supported in \(\ker V(a')\), as in the proof of
Lemma~\ref{wall:incoming-prescription}.  Refinement to a small
displacement on either side therefore preserves that
coefficient.  An inverse image on an old simple ray lies
on a new simple ray as well; all remaining coefficients are zero.
Uniqueness in that lemma identifies the whole pushed system.
\end{proof}

\subsection{Incoming coefficients across a mutation}

\begin{proposition}\label{wall:coefficient-transport}
Let \(F_{\rm old}\) and \(F_{\rm new}\) be finite Laurent
polynomials, taken as values in the all-negative chambers
of the systems for \(C\) and \(C'\), respectively.
Suppose, in the common rational torus, that
\[
 F_{\rm old}=\phi_{p,Q}(F_{\rm new}).
\]
Then
\begin{equation}\label{wall:incoming-transport}
 \mu(w)=w+r[-n(w)]_+p,\qquad
 A'_{\mu(w)}(F_{\rm new})
 =\tau^{[-n(w)]_+}A_w(F_{\rm old}).
\end{equation}
The label map \(\mu\) is a bijection.
\end{proposition}

\begin{proof}
Compare the equality in the common rational ring of the preceding
proof.
Choose \(h(c)<-1\) for \(c\ne p\), and
\(|h(p)|<(b_0+1)^{-1}\).
For every supported nonpure root \(kp+u\),
the estimate \(k\le b_0|u|_{\ne p}\) shows that
\(h(kp+u)<0\).  A short path across the pure cut here
meets no other wall.
The old value on its positive side is the finite
polynomial \(F_{\rm new}\).  On its negative side the
pushed value is
\[
 S_\tau(F_{\rm old})
 =\phi_{-p,Q^\vee}^{-1}(F_{\rm new}).
\]
Thus these are the values of the new transported expression
on the two sides.

Continue to any required point within one open half-space.
Only nonpure operations are crossed.  By
Lemma~\ref{wall:fiber}, at each fixed non-\(p\)
exponent they take a finite Laurent \(p\)-fiber to a finite
Laurent \(p\)-fiber.  Therefore both descriptions read the
same finite Laurent polynomial in \(Z\).  Its coefficients
are independent of which of the two completions is used.

If \(n(w)>0\), the incoming direction of \(w\) lies
on the identity piece, so its label and coefficient remain
unchanged.  If \(n(w)<0\), its label is \(S(w)\) and
its coefficient is multiplied by \(\tau^{-n(w)}\).
When \(n(w)=0\), the incoming direction lies on the cut.
The pure operation fixes every potential source \(w-jp\), since
\(n(w-jp)=0\). Every wall through that incoming point also preserves
the coefficient of \(X^w\), by the argument for
\eqref{wall:incoming-coefficient}. We may therefore compute it at a
small displacement on either side. Both piecewise maps fix its label
and coefficient. These cases give \eqref{wall:incoming-transport}.
Since \(n(\mu(w))=n(w)\),
the inverse label map is
\(v\mapsto v-r[-n(v)]_+p\).
\end{proof}

\subsection{The complete generalized mutation rule}

We verify that the formal mutation just constructed is the
mutation of Section~\ref{sec:patterns}, including its
coefficient rule.  Fix \(k\), and put
\(A=q_{k,0}\), \(B_*=q_{k,r_k}\), and
\(\tau=B_*/A\).  Define
\begin{equation}\label{wall:monomial-map}
 Ee_k=-e_k+r_k[\widehat b_k]_+,\qquad
 Ee_i=e_i\quad(i\ne k),\qquad
 E_A(X^w)=A^{w_k}X^{Ew}.
\end{equation}
Here frozen basis vectors are included among the fixed vectors.
The diagonal entry \(b_{kk}=0\) gives \(E^2=1\).
Evaluation on each generator proves
\begin{equation}\label{wall:actual-mutation}
 \mu_k^*=\phi_{p_k,Q_k}E_A.
\end{equation}
For the \(k\)-th generator, the right side is
\[
 \frac{A}{x_k}(M_k^+)^{r_k}
 Q_k\bigl(M_k^-/M_k^+\bigr),
\]
which is precisely \eqref{patterns:exchange}; the other
generators are fixed.

Let \(F\) be the \(n\times n\) identity matrix except for
\[
 F_{kk}=-1,\qquad F_{kj}=r_k[-b_{kj}]_+\quad(j\ne k).
\]
The matrix mutation \eqref{patterns:matrix} reads
\begin{equation}\label{wall:matrix-factorization}
 \widehat B'=E\widehat BF.
\end{equation}
Its new roots, pulled back by \(E\), are consequently
\[
 Ep'_k=-p_k,\qquad
 Ep'_j=p_j+r_k[-b_{kj}]_+p_k\quad(j\ne k).
\]
For \(j\ne k\), put \(\alpha=b_{kj}\).
The coefficient character in \(E_A(X^{p'_j})\) is
\(A^\alpha\), since the \(k\)-th coordinate of \(p'_j\)
is \(\alpha\).  Recalling
\eqref{patterns:coefficients}, we have
\[
 \bar q'_{j,s}=
 \begin{cases}
  \bar q_{j,s}A^{-s\alpha},&\alpha\ge0,\\
  \bar q_{j,s}B_*^{-s\alpha},&\alpha\le0,
 \end{cases}
 \qquad \bar q_{j,s}=q_{j,s}/q_{j,0}.
\]
After substitution of \(A^\alpha X^{Ep'_j}\), this is
the old input function if \(\alpha\ge0\), and the old
function evaluated at
\(\tau^{-\alpha}X^{Ep'_j}\) if \(\alpha\le0\).
At \(k\), reversal of the coefficient tuple and division
by its new constant term gives \(Q_k^\vee\).
These are exactly \eqref{wall:new-incoming}.

The new form is \(\Omega'=E^t\Omega E\).
For \(i\ne k\), computation from
\eqref{wall:matrix-factorization} gives
\[
 \begin{split}
 \Omega'(p'_i,w)
 &=\Omega\bigl(p_i+r_k[-b_{ki}]_+p_k,Ew\bigr)\\
 &=\delta_i n_i(w)
   +r_k\bigl(\delta_i[b_{ik}]_+
               -\delta_k[-b_{ki}]_+\bigr)n_k(w).
 \end{split}
\]
The last coefficient vanishes since \(DB\) is alternating.
For \(i=k\), both the root and the corresponding coordinate
change sign.  Hence the new data still satisfy
\eqref{wall:compatibility}.  This proves compatibility
for arbitrary symmetrizers.
It also proves that the construction can be iterated with
all frozen rows retained.

This monomial change also identifies incoming coefficients.
The equality \(\Omega'=E^t\Omega E\) carries an incoming
direction to the corresponding incoming direction in the
pulled-back system.  For an exponent \(w\) in the new seed,
\(E_A\) carries its coefficient to \(A^{w_k}\) times that
coefficient at \(Ew\).  Thus the monomial change is a
bijection on incoming labels, with endpoint-monomial
multipliers.  Combining this observation with
Proposition~\ref{wall:coefficient-transport} gives the full
incoming-coefficient transport for mutation.

\subsection{Arbitrary coefficient representatives}

The freedom in the common coefficient scales is accounted for
by the following elementary rescaling statement.

\begin{lemma}\label{wall:rescaling}
Two representatives rooted at the same seed differ, at every
seed, by rescaling each cluster variable by an element of the
coefficient group.  The same holds for their cluster monomials.
\end{lemma}

\begin{proof}
Denote the two representatives by superscripts
\({\rm a}\) and \({\rm c}\), and suppose at one seed
that, for coefficient-group elements \(t_i\),
\begin{equation}\label{wall:rescale-invariant}
 x_i^{\rm a}=t_ix_i^{\rm c},\qquad
 \frac{\bar q^{\rm a}_{j,s}}{\bar q^{\rm c}_{j,s}}
 =\prod_i t_i^{s b_{ij}}.
\end{equation}
The normalized exchange functions then agree after substitution.
Writing
\(\lambda_k=q^{\rm a}_{k,0}/q^{\rm c}_{k,0}\),
the exchange relation gives
\begin{equation}\label{wall:rescale-mutation}
 t'_i=t_i\quad(i\ne k),\qquad
 t'_k=\lambda_k t_k^{-1}
       \prod_i t_i^{r_k[b_{ik}]_+}.
\end{equation}
We verify that \eqref{wall:rescale-invariant} persists.
For \(j\ne k\), put \(\alpha=b_{kj}\).
Using \eqref{wall:matrix-factorization},
\begin{equation}\label{wall:rescale-check}
 \prod_i(t'_i)^{s b'_{ij}}
 =\left(\prod_i t_i^{s b_{ij}}\right)
   \lambda_k^{-s\alpha}
   \prod_i t_i^{s r_kb_{ik}[-\alpha]_+}.
\end{equation}
If \(\alpha\ge0\), the last product is one and
the constant-endpoint coefficient rule gives the
right side of \eqref{wall:rescale-check}.
If \(\alpha\le0\), use
\[
 \frac{q^{\rm a}_{k,r_k}}{q^{\rm c}_{k,r_k}}
 =\lambda_k\prod_i t_i^{r_kb_{ik}};
 \]
the leading-endpoint rule gives exactly the same
right side.  At \(k\), reversing the coefficient
tuple gives
\[
 \frac{\bar q'^{\,\rm a}_{k,s}}
      {\bar q'^{\,\rm c}_{k,s}}
 =\frac{\bar q^{\rm a}_{k,r_k-s}/
                   \bar q^{\rm c}_{k,r_k-s}}
        {\bar q^{\rm a}_{k,r_k}/
                   \bar q^{\rm c}_{k,r_k}}
 =\prod_i t_i^{-s b_{ik}}
 =\prod_i(t'_i)^{s b'_{ik}},
\]
because \(b_{kk}=0\) and the \(k\)-th column changes sign.
Thus the invariant propagates, independently of the
allowed new uniform coefficient scalings.

Starting with the same reference seed, take
\(t_i=1\).  Every variable of an arbitrary representative
is therefore a coefficient-group monomial times
the variable of the canonical representative.
The same holds for cluster monomials.
This proves the lemma.
\end{proof}

It follows that positivity in the universal canonical
representative implies positivity in \(\N[\PP]\) for
all representatives: specialize the universal coefficient
symbols to their elements of \(\PP\) and multiply by
the rescaling monomial.

\section{Laurent positivity}\label{wall:laurent}

\begin{lemma}\label{wall:incoming-monomial}
In its own seed, a cluster monomial \(cX^m\), with
\(m_i\ge0\) in mutable coordinates and with \(c\) a
coefficient-group monomial, has incoming coefficient \(c\)
at \(m\) and zero at every other exponent.
\end{lemma}

\begin{proof}
By \eqref{wall:compatibility},
\(\Omega(p_i,m)=-\delta_i m_i\le0\).
All transported values have support in \(m+C^+\).
Fix \(w=m+r\) with \(0\ne r\in C^+\), and start in
the all-negative chamber at a generic \(h_-\).
Follow \(h_-+sV(w)\), \(s\ge0\), towards the incoming
direction of \(w\).  A crossed root \(a\) must satisfy
\(\Omega(a,w)>0\), since its value starts negative
and can change sign only with positive slope.
Any nonidentity contribution from \(m\) to \(w\)
would require
\[
 r=\sum_j t_ja_j,\qquad t_j>0,
\]
with roots crossed by this path.
It would follow that \(\Omega(r,w)>0\).
But
\[
 \Omega(r,w)=\Omega(r,m+r)=\Omega(r,m)\le0,
\]
a contradiction.  The calculation may be made in the
finite interval between \(m\) and \(w\).
The coefficient at \(m\) remains \(c\), because a sum
of nonzero roots in \(C^+\) cannot be zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose the reference seed and a finite mutation word leading
to the seed of the given cluster monomial.
Add the auxiliary frozen rows and variables used in
\eqref{wall:seed-lattice}.  The generalized Laurent
phenomenon, Theorem~\ref{thm:laurent}, supplies a
finite Laurent expression for the monomial in every
intermediate seed.

In the terminal seed, write the cluster monomial as \(X^m\),
including its frozen factor in \(m\).
Lemma~\ref{wall:incoming-monomial} gives the single incoming
coefficient one at \(m\).
For each adjacent pair, the monomial map \(E_A\)
places their expressions in one lattice, and
\eqref{wall:actual-mutation} gives the rational
relation required in
Proposition~\ref{wall:coefficient-transport}.
The incoming labels are carried by its bijection,
and the scalar factors are Laurent monomials in
the two endpoint coefficients.  Thus, going back
along the word, the incoming data in the reference
seed still consist of a single positive coefficient.
Theorem~\ref{wall:positive-functions} and
Proposition~\ref{wall:positive-recurrence} prove
positivity of every coefficient in the
reference-seed Laurent expression.

The coefficient semiring is the fixed
one in \eqref{patterns:positive-ring}.
In the canonical representative,
\(q'_{j,0}=q_{j,0}\) for \(j\ne k\).
Reversal interchanges the endpoint coefficients at
the mutated vertex; the other endpoint rules use only
endpoint monomials.  Every intermediate coefficient
is either an initial interior coefficient, possibly
with its index reversed, multiplied by an endpoint
Laurent monomial, or is itself an endpoint Laurent
monomial.  The same is true of all scalar factors in
\eqref{wall:incoming-transport}.
Consequently every positive operation above takes
place in that fixed semiring.  If the initial
endpoints are one, no initial interior coefficient
is inverted.

Finally set \(Y_1=\cdots=Y_n=1\).
This is a homomorphism on the finite Laurent ring
already obtained, and it recovers the original
mutation word and monomial.  Coefficients of
coincident monomials are added, preserving positivity.
This proves the canonical-representative assertion.
Lemma~\ref{wall:rescaling}, followed by specialization to
\(\PP\), proves the assertion for every allowed
coefficient representative.
\end{proof}

\section{Finite algebras for the coefficients}\label{coeff:section}

We realize the coefficients in
Proposition~\ref{hall:coefficient-object} as dimensions of explicitly
constructed finite algebras. We work over \(\Q\); dimensions are
preserved by finite extensions used to split points. We allow the zero
algebra, of dimension zero.

\subsection{A finite algebra for an elementary coefficient}
Fix \(a,b,m,k,p,q\) as in Section~\ref{geo:sec-gale}, and put
\(A=ka\), \(B_0=kb\), and \(M=1+\max(a,b)\).
Choose polynomials \(P_A,P_B\) with rational coefficients, of degrees
at most \(A-1\) and \(B_0-1\), respectively. Perturb the Gale
equations to
\begin{equation}\label{coeff:particle-system}
 \begin{aligned}
 a_i^p\prod_j(a_i-b_j)^m-T^b+T^MP_A(a_i)&=0,\\
 (-b_j)^q\prod_i(a_i-b_j)^m-T^a+T^MP_B(b_j)&=0.
 \end{aligned}
\end{equation}
The coefficients can be chosen so that the full zero scheme over
\(\overline{\Q(T)}\) is finite and reduced. Indeed, over \(\Q(T)\)
the factor \(T^M\) is a unit, so the same value and first-derivative
interpolation used for the Young deformation applies. The nonempty
open condition on the coefficient parameters contains a rational point.

The attached factor of \eqref{coeff:particle-system} has the same
ungraded \(G_k\)-representation as \(\cD_k^{p,q}\).
Insert a parameter \(s\) before both perturbations, localize at all particle
coordinates, take \(T\)-saturation, and then complete in \(T\).
At a special point, normalize a curve from the locus \(T\ne0\).
All coordinates are integral on that curve. The right sides of the
original product equations now have the form
\[
 T^b\bigl(1-sT^{M-b}P_A(a_i)\bigr),\qquad
 T^a\bigl(1-sT^{M-a}P_B(b_j)\bigr).
\]
The parenthesized factors have residue one. Multiplication of the
equations in any equal-center cluster therefore gives exactly the
balance and center equations proved in Section~\ref{geo:sec-gale}.
Every nonzero center lies in the same fixed finite root set of
\[
 P_k(z)=\prod_{h=1}^k(z^h-\sigma_k^h),\qquad
 \sigma_k=(-1)^{bq+mab(k-1)}.
\]
The inverted coordinates take only nonzero values there. Their inverses
are consequently integral on the reduced special support, and then
integral on the whole special algebra by nilpotence of its nilradical.
The special algebra is finite over \(\Q[s]\).

Lemma~\ref{geo:completion-lemma} makes the completed algebra a finite
direct factor over \(\Q[s][[T]]\). After \(T\) is inverted, it is
finite locally free over the connected regular one-dimensional ring
\(\Q[s][[T]][T^{-1}]\), so its isotypic ranks are constant.

Its endpoint fibers are the complete attached factors. Indeed, after
inverting \(T\), the equations are the displayed square system with
the perturbations multiplied by \(s\).
At \(s=0,1\), consider a full Artin local solution whose reduced
particle coordinates have valuation zero. The coordinates and their
inverses are integral over a finite extension of \(\Q[[T]]\):
a monic equation for a reduced coordinate becomes a monic equation
in the local algebra after taking a power that kills its nilradical.
Thus the whole local solution extends to the localized completion.
Conversely, the center calculation gives exactly these valuations on
the selected factor. Completion commutes with the endpoint quotients,
and the direct factor retains every local Artin length. The fibers
at \(s=0\) and \(s=1\) therefore have the same character.

For partitions \(\lambda=(\lambda_1,\ldots,\lambda_r)\vdash A\)
and \(\mu=(\mu_1,\ldots,\mu_t)\vdash B_0\), fix labeled blocks
of these sizes and give them coordinates \(u_1,\ldots,u_r\) and
\(v_1,\ldots,v_t\). Let \(I_{\lambda\mu}\) be the ideal in
\(\Q[T,u,v]\) generated by
\begin{equation}\label{coeff:block-equations}
 \begin{aligned}
 u_i^p\prod_{j=1}^t(u_i-v_j)^{m\mu_j}-T^b+T^MP_A(u_i)&=0,
       &&1\le i\le r,\\
 (-v_j)^q\prod_{i=1}^r(u_i-v_j)^{m\lambda_i}-T^a+T^MP_B(v_j)&=0,
       &&1\le j\le t.
 \end{aligned}
\end{equation}
Set
\[
 \Delta=\prod_{i<i'}(u_i-u_{i'})\prod_{j<j'}(v_j-v_{j'}),
 \qquad Z=\prod_i u_i\prod_j v_j,
\]
and define, in the order displayed,
\begin{equation}\label{coeff:saturation}
 J_{\lambda\mu}=I_{\lambda\mu}:(T\Delta)^\infty,
 \qquad
 K_{\lambda\mu}=(J_{\lambda\mu}\bmod T):Z^\infty,
 \qquad
 R_{\lambda\mu}=\Q[u,v]/K_{\lambda\mu}.
\end{equation}
The first saturation selects the exact equality pattern on the generic
fiber and takes its full horizontal closure. The second selects
nonzero centers. Distinct generic blocks can collide at \(T=0\);
taking their horizontal closure before selecting nonzero centers
retains the resulting lengths.

Let \(m_d(\lambda)\) denote the multiplicity of the part \(d\) in
\(\lambda\), and define
\[
 W_{\lambda\mu}=
 \prod_d S_{m_d(\lambda)}\times\prod_d S_{m_d(\mu)}.
\]
It permutes blocks of equal size and acts on
\(R_{\lambda\mu}\).

\begin{proposition}\label{coeff:finite-algebra}
The algebra \(R_{\lambda\mu}\) is finite, and the coefficient of
\(e_\lambda(\alpha)e_\mu(\beta)\) in the local wall coefficient
of charge \(k(a,b)\) is
\begin{equation}\label{coeff:dimension}
 n_{\lambda\mu}=\dim_\Q
                  R_{\lambda\mu}^{W_{\lambda\mu}}.
\end{equation}
\end{proposition}

\begin{proof}
Over a splitting field of \(\Q((T))\), the perturbed attached
factor is a finite reduced \(G_k\)-set. Each \(G_k\)-orbit whose
point stabilizers are conjugate to \(S_\lambda\times S_\mu\) meets
the chosen exact labeled block stratum in one orbit of the normalizer
quotient
\(N_{G_k}(S_\lambda\times S_\mu)/(S_\lambda\times S_\mu)
=W_{\lambda\mu}\). This action is free on the exact block stratum.
Thus its invariant function space has dimension one for every such
\(G_k\)-orbit.

After the first saturation in \eqref{coeff:saturation}, \(T\) is
a nonzerodivisor. Complete
\[
 \Q[T,u,v,Z^{-1}]/J_{\lambda\mu}
\]
in \(T\). Its special fiber is the localization of
\(\Q[u,v]/(J_{\lambda\mu}\bmod T)\) at \(Z\). The center calculation
makes its selected support finite, with \(Z\) nonzero at every point.
The image in this finite-dimensional localization has injective, hence
bijective, multiplication by \(Z\). Thus localization equals the
quotient by \(Z\)-torsion, namely
\[
 \Q[u,v]/((J_{\lambda\mu}\bmod T):Z^\infty)
 =R_{\lambda\mu}.
\]
The generator-lifting argument of Lemma~\ref{geo:completion-lemma}
makes the completion finite over \(\Q[[T]]\). Completion preserves
the nonzerodivisor \(T\), so this finite module is torsion-free over
the discrete valuation ring \(\Q[[T]]\), hence free.
Characteristic-zero averaging makes the invariant submodule a direct
summand; it commutes with base change and has the same rank in the two
fibers, including all nonreduced special lengths. Therefore its
special dimension equals the number of generic
\(G_k\)-orbits of the indicated Young type. The character identity
in Proposition~\ref{hall:coefficient-object} identifies that number with
\(n_{\lambda\mu}\).
\end{proof}

The invariant algebra itself has explicit equations. For each group of
equal \(\lambda\)-parts adjoin variables for the elementary symmetric
functions of the corresponding \(u_i\); do the same for the equal
\(\mu\)-parts and the \(v_j\). Eliminate \(u,v\) from
\(K_{\lambda\mu}\) together with these defining equations.
The resulting quotient in the new variables is
\(R_{\lambda\mu}^{W_{\lambda\mu}}\). To see surjectivity,
average any lift of an invariant residue class. The invariant
polynomial ring for each permutation block is generated by its
elementary symmetric functions. Elimination gives exactly the kernel.

\subsection{Effective choices}
The generic perturbations can be chosen by a terminating rational
procedure. Enumerate integer coefficient tuples for \(P_A,P_B\).
For each tuple, use a Gr\"obner basis over \(\Q(T)\) to test
\[
 (F_1,\ldots,F_{A+B_0},\det\operatorname{Jac}F)=(1),
\]
where \(F\) denotes the left sides of
\eqref{coeff:particle-system}. A successful test says that every
affine zero has invertible Jacobian, so the zero scheme is finite and
reduced. The nonempty generic open set contains an integer tuple:
after clearing denominators, a nonzero polynomial in \(T\) and
the parameters has a nonzero coefficient when viewed as a polynomial
in \(T\), and the integer
lattice is Zariski dense. Enumeration therefore terminates.
Saturation, elimination, finite standard monomial bases, invariant
subspaces, and their multiplication tables are then finite rational
computations.

\subsection{A finite formula for a whole Laurent expansion}
Fix a mutation word and a cluster monomial in its final seed, using the
universal canonical representative of Theorem~\ref{thm:main}. Append
the auxiliary frozen variables \(Y_1,\ldots,Y_n\) used in the
global proof. Let \(\widehat F\) be the resulting cluster monomial,
expressed in the initial variables. The initial roots \(p_i\) have auxiliary coordinates
\((p_i)_{Y_j}=-\delta_{ij}\).
Transporting the unique incoming monomial backwards determines an
exponent \(g\) and an endpoint coefficient monomial \(\eta\).
For a mutation at \(k\) with new exponent \(u\), use the current
old-seed data and the map \(E\) from \eqref{wall:monomial-map}.
The inverse update is
\begin{equation}\label{coeff:inverse-incoming}
 g_{\rm old}=Eu-r_k[-u_k]_+p_k,\qquad
 \eta_{\rm old}=\eta_{\rm new}
                  q_{k,0}^{[u_k]_+}q_{k,r_k}^{-[-u_k]_+}.
\end{equation}
It follows directly by inverting the incoming-coefficient identity in
Section~\ref{wall:mutation}; in particular all factors in \(\eta\)
are endpoint monomials.

The positive recurrence implies that every transported support lies
in \(g+\sum_i\N p_i\). Start with the finite Laurent expression
supplied by Theorem~\ref{thm:laurent}. Its transports have support in a finite
union of translates of the free positive root cone. In each finite
interval below a target exponent outside \(g+\sum_i\N p_i\),
the incoming coefficient and every predecessor outside that cone
are zero. Induction in the recurrence proves the assertion.

Compute the lowest valuation of the final rational expression in
each \(Y_j\) directly from the exchange word. All these expressions
are subtraction-free in independent positive variables. Lowest terms
of summands therefore cannot cancel. Let \(\widehat b_{ik}\) denote
the current auxiliary extended exchange matrix. If \(\ell_i\) are
the current \(Y_j\)-valuations of all seed variables, including the
original frozen variables and the auxiliary \(Y\)'s, mutation at
\(k\) gives
\begin{equation}\label{coeff:tropical-bound}
 \ell'_k=-\ell_k+r_k
    \min\left\{\sum_i[\widehat b_{ik}]_+\ell_i,
                 \sum_i[-\widehat b_{ik}]_+\ell_i\right\}.
\end{equation}
Endpoint coefficients have \(Y_j\)-valuation zero, and the minimum
over the exchange sum is attained at an endpoint, which proves the
formula. Let \(L_j\) be the resulting valuation of the final cluster
monomial. By its Laurent finiteness this is the minimum
\(Y_j\)-exponent.

An exponent \(g+\sum_i k_ip_i\) in its support consequently satisfies
\begin{equation}\label{coeff:box}
 0\le k_j\le K_j:=g_{Y_j}-L_j.
\end{equation}
This gives a finite box using only the matrix and coefficient mutations,
the incoming update, and the valuation recursion.

For \(1\le i\le n\) and \(1\le s\le r_i\), let \(\bar q_{i,s}\)
denote the initial coefficient ratios defined in
Section~\ref{sec:patterns}. Write
\(\mathbf k=(k_1,\ldots,k_n)\), \(\mathbf K=(K_1,\ldots,K_n)\), and
\(\beta=(\beta_{i,s})_{1\le i\le n,\,1\le s\le r_i}\), with
componentwise inequalities for these indices.
There are explicitly constructible finite
\(\Q\)-algebras \(\cA_{\mathbf k,\beta}\)
such that
\begin{equation}\label{coeff:whole-expansion}
 \widehat F=\eta
 \sum_{0\le\mathbf k\le\mathbf K}X^{g+\sum_i k_ip_i}
 \sum_{\substack{\beta_{i,s}\ge0\\
                  \sum_s s\beta_{i,s}=k_i\ (1\le i\le n)}}
 \dim_\Q\cA_{\mathbf k,\beta}
                    \prod_{i,s}\bar q_{i,s}^{\beta_{i,s}}.
\end{equation}
Keep every initial coefficient separately labeled.
Construct the wall operations only through total root degree
\(\sum_jK_j\). Replace each two-input coefficient by the algebra of
Proposition~\ref{coeff:finite-algebra}. Products of coefficients are
realized by tensor products, and finite sums by direct products of
finite algebras; the coefficients zero and one are represented by the
zero algebra and \(\Q\). Integral powers of a wall function use ordered slot
choices, with one tensor product for each choice. The finite labeled
perturbation construction and the positive recurrence use precisely
these operations. The wall construction proceeds through finitely many
root degrees; at each degree it crosses finitely many generic joints,
with the local positive expressions constructed by the uniform induction
on label weight in Proposition~\ref{wall:many-input}. Once these wall
coefficients are fixed, the recurrence of
Proposition~\ref{wall:positive-recurrence} strictly decreases root
degree. These three finite procedures construct
\(\cA_{\mathbf k,\beta}\) in finitely many steps.

All geometric choices can be made over \(\Q\). At each finite stage,
the directions and supports are rational and finite in number.
Choose rational original-line translations with distinct parallel
lines and no triple original intersection, and compute subsequent
joints by rational linear algebra. The local construction includes
multiple generated intersections and overlapping rays. In higher
rank, choose rational generic points and displacements in the required
cells, avoiding the finitely many forbidden proper linear subspaces.
Enumerating rational candidates and testing these conditions by exact
linear algebra terminates.

The displayed weight constraint follows because the
initial coefficient \(\bar q_{i,s}\) has root weight \(sp_i\).

Finally set \(Y_1=\cdots=Y_n=1\) in the finite expression
\eqref{coeff:whole-expansion}. If several lifted exponents project to
the same old exponent, sum their finitely many coefficient algebras
by a direct product. Thus column dependencies, nonprimitive columns,
and zero projected roots are covered. The rational algorithm constructs
the coefficient algebras over the universal independent parameters;
positive specialization then gives the coefficient-group statement.

\begingroup
\setstretch{1.0}

\endgroup
\end{document}